\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Primes in arithmetic progressions with a choice of classes modulo a large factor},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\ind}{\mathbf 1}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hc}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ov}{\overline}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}

\newcommand{\cH}{\mathcal H}

\newcommand{\cL}{\mathcal L}
\newcommand{\cN}{\mathcal N}

\newcommand{\cT}{\mathcal T}
\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}
\newcommand{\cW}{\mathcal W}
\newcommand{\cX}{\mathcal X}
\newcommand{\EE}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\F}{\mathbb F}
\newcommand{\hh}{\mathbf h}
\newcommand{\bk}{\mathbf k}

\newcommand{\bu}{\mathbf u}
\newcommand{\bv}{\mathbf v}
\newcommand{\be}{\mathbf e}
\newcommand{\bx}{\mathbf x}

\newcommand{\bz}{\mathbf z}
\newcommand{\les}{\ll_*}
\newcommand{\gap}{\prec}
\newcommand{\st}{\sideset{}{^*}\sum}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\op}{\mathrm{op}}
\newcommand{\ph}{\varphi}
\newcommand{\cond}{\operatorname{cond}}
\newcommand{\Kl}{\operatorname{Kl}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\res}{\mathcal S}

\makeatletter
\renewcommand*\l@section{\vskip2.8pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\Large\bfseries Primes in arithmetic progressions with a choice\\[3pt]
of classes modulo a large factor\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $0<\delta<1/19926$. We prove a Bombieri--Vinogradov
estimate for moduli $qr\le X^{1/2+\delta}$ with $\log_X r$
in a specified interval just above $1/10$.
If its lower endpoint is $\rho_0$, fix $0\le\nu<\rho_0-4\delta$.
For each $q$ one may choose a set of reduced classes modulo $q$
with at most $X^\nu$ distinct quotients.
For each $r$ one may then choose a member of the set
and any reduced lift modulo $qr$. The sum of the absolute errors
admits arbitrary logarithmic savings, with a maximum over the
endpoint. Both factors of the modulus may be prime.
For convolutions away from equal lengths we give an estimate
for all reduced classes, with a power saving after removing small
conductors. The two estimates use a common moment for four
translates of a Kloosterman sum. Translating all the frequency
variables by multiples of the same integer gives enough shifts
for the moment. Multiplicities in a second linear form are
controlled by averaging the weights over its kernel and using
two different norms of the resulting matrix.
\end{abstract}
\tableofcontents
\section{How many choices can one make on a common factor?}\label{sec:main}

Consider the moduli $qr$ with $q$ near $X^{0.4}$ and $r$
near $X^{0.1}$. Even when $qr$ is a little larger than $\sqrt X$,
we would like to estimate the errors in counting primes
in the worst reduced class for each $qr$. One can first fix
a class modulo $q$ and let the lift vary with $r$. We ask how
much of the first choice can also be made after seeing $r$.

For a positive integer $\ell$ and a unit $a\bmod\ell$ put
\[
  \Delta_\ell(n,a)=\ind_{n\equiv a\bmod\ell}
              -\frac{\ind_{(n,\ell)=1}}{\ph(\ell)},\qquad
  E_f(X,\ell,a)=\max_{0\le y\le X}
                  \abs{\sum_{n\le y} f(n)\Delta_\ell(n,a)} .
\]
Write $G_q=(\Z/q\Z)^\times$ and
$\cB/\cB=\{b_1b_2^{-1}:b_1,b_2\in\cB\}$ for $\cB\subseteq G_q$.
A maximum over an empty set is zero. We use the interval
\begin{equation}\label{eq:band}
  \mathcal I_\delta=
    \left(\frac1{10}+\frac{17}5\delta,\
                   \frac{245}{2442}-\frac{1273}{407}\delta\right).
\end{equation}

\begin{thm}\label{th:main}
Fix $0<\delta<1/19926$ and a closed interval
$I\subset\mathcal I_\delta$. Fix $0\le\nu<\inf I-4\delta$.
Set $Y=X^{1/2+\delta}$.
For $f=\Lambda$ or $f=\ind_{\Pp}$, the indicator of the primes,
and any $A>0$,
\begin{equation}\label{eq:result}
 \sum_{q\le Y}
  \max_{\substack{\cB\subseteq G_q\\|\cB/\cB|\le X^\nu}}
  \sum_{\substack{qr\le Y\\ \log_X r\in I}}
  \max_{\substack{a\in G_{qr}\\a\bmod q\in\cB}}
    E_f(X,qr,a)\ll_{A,I,\delta,\nu} X(\log X)^{-A}.
\end{equation}
\end{thm}

In particular the set may consist of any $\lfloor X^{\nu/2}\rfloor$
reduced classes. A geometric progression of length at most
$X^\nu/2$ is also allowed, since its quotients have at most
twice as many exponents. A subset of a coset of a subgroup of
order at most $X^\nu$ is another example. The set for each $q$
may be chosen using all the errors. Two values of $r$ can use
different members, with no restriction on the number of times
a member is used. Even the endpoint can be chosen for each
lift separately.

For example, the following rows give admissible choices.
The last column is the exponent of the size of an arbitrary list.
\begin{equation}\label{eq:example}
\begin{array}{c|c|c|c}
  \log_XY & I &\nu & \nu/2\\ \hline
   0.50005 &[0.1001702,0.1001710]&0.09997&0.049985\\
   0.50004 &[0.10018,0.10020]&0.10001&0.050005
\end{array}
\end{equation}
The factor $r$ may be a prime and so may the cofactor $q$.
There is no coprimality condition between the two factors.
For a wider interval at a lower level, one can take
$Y=X^{0.50001}$ and $0.10004\le\log_X r\le0.10029$ with
any $\nu<0.1$. The upper endpoint minus the lower endpoint
in \eqref{eq:band} is $2(1-19926\delta)/6105$.

\subsect{How many moduli occur}
If $I=[\rho_1,\rho_2]$ has positive length, a positive proportion
of the moduli already have a prime factor in the specified interval.
In each $(cY,Y]$, $0\le c<1$ fixed, that proportion tends to
\begin{equation}\label{eq:prop}
       \sum_{j=1}^4\frac{(-1)^{j-1}}{j!}
                      \left(\log\frac{\rho_2}{\rho_1}\right)^j .
\end{equation}
Indeed, five such primes have product greater than $Y$.
In inclusion--exclusion up to four terms, replacing counts
of multiples by their lengths costs $O(X^{4\rho_2})=o(Y)$.
Mertens' formula gives \eqref{eq:prop}, since the contribution
from repeated primes to the harmonic sums is $o(1)$.
A given modulus may occur more than once in \eqref{eq:result}.

\subsect{Relation to other distribution theorems}
The Bombieri--Vinogradov theorem \cite{Bomb,Vino,IK} allows
all reduced classes and all moduli up to
$\sqrt X(\log X)^{-B(A)}$. The conjecture of Elliott and
Halberstam \cite{EH} would allow all moduli up to $X^{1-\eps}$
for every fixed $\eps>0$. Both the factor condition and the
restriction on projections in Theorem~\ref{th:main} matter.
For instance, assigning to each $r$ a different projection
with all off-diagonal quotients distinct can violate the
restriction even in a single dyadic interval of $r$.

The closest comparison for the positions of the maxima is
Maynard \cite[Theorem~1.2]{May}. His modulus has three factors
of prescribed sizes. For each of the first two factors taken
together, he allows one projection and all lifts as the third
factor varies. Here the corresponding set of projections
can have power size, and the large factor does not require
a prescribed divisor. The ranges of sizes also differ.
Maynard's Theorem~1.1 gives full uniformity for a two-factor
family with a weaker error depending on the excess in the
exponent. His Theorem~1.3 concerns a minorant. We use
his Proposition~5.4 on three smooth variables.

The distinction between choices of classes is already important
for estimates with weights on the modulus, as in
\cite{BFI,BFIerr,MayI,LiMulti}. For the same fixed integer
class over all moduli see \cite{Column,LiFixed,Zhou,Cubic}.
The small rational representatives in \cite{Heights} also
permit a change of class with the modulus, subject to a height
restriction. No height restriction is placed on members of
$\cB$ here. In the other direction, the estimate of \cite{Heights}
does not require a divisor in \eqref{eq:band}.

For arbitrary classes, Myung \cite[Theorems~1.6 and 1.7]{Myung}
considers smooth moduli and moduli with several prescribed prime
factors. In \cite{Bal,Div,Trees,Dil} there are estimates for
families with prescribed divisors. For example, the level in
\cite[Theorem~1.1]{Dil} can approach $1/2+1/514$, with two
divisors satisfying linked size conditions and a maximum over
every reduced class. Our reason for singling out the interval
\eqref{eq:band} is that one divisor in it will suffice both
for all the unbalanced products and for the estimate with
a set of choices at the centre.

\section{The bilinear range and the two uses of a rectangle}\label{sec:range}

Write $n\sim N$ for $N<n\le2N$. A divisor bound on a sequence
means a bound by $\tau(n)^B(\log x)^B$ for some fixed $B$,
where $\tau$ is the divisor function. For a character $\chi$
write $\cond\chi$ for its primitive conductor and set
\begin{equation}\label{eq:projection}
 U_L(n,\ell,a)=\ind_{n\equiv a\bmod\ell}
    -\frac1{\ph(\ell)}\sum_{\substack{\chi\bmod\ell\\\cond\chi\le L}}
                                      \ov{\chi(a)}\chi(n).
\end{equation}
Thus $U_1=\Delta_\ell$. This removal of small conductors is
as in \cite{Drap,Pasc}. Write $U\gap V$ for $U\le Vx^{-\eta}$
with a fixed $\eta>0$. Constants may depend on the fixed
gaps and divisor bounds.

\begin{thm}\label{th:away}
Let $x=MN$, $x^{0.49}\le QR\le x^{0.51}$, $1\gap R$, and put
\[
  K=N/Q,\qquad Z=\max(1,(QR)^2/x),\qquad E=Z^4 R^2/\sqrt Q.
\]
Assume
\begin{equation}\label{eq:away}
     Z\gap K,\qquad Z^2K\gap R,\qquad
             Z\le R^{0.003},\qquad E^{245}Z^{36}\gap R^2 .
\end{equation}
For two divisor-bounded complex sequences $\alpha_n,\beta_m$
and every sufficiently small fixed $\kappa>0$, there is
$c>0$ such that
\begin{equation}\label{eq:bilin}
 \sum_{q\sim Q}\sum_{r\sim R}\max_{a\in G_{qr}}
 \abs{\sum_{n\sim N,\ m\sim M}\alpha_n\beta_m
                 U_{x^\kappa}(nm,qr,a)}
                 \ll x^{1-c}.
\end{equation}
For $U_1$ the bound is $\ll_A x(\log x)^{-A}$ for every
$A>0$ if either sequence satisfies the Siegel--Walfisz
condition with auxiliary coprimality. For $\alpha$ this means
that for some fixed $B'$ and all $D>0$, $v,h\ge1$ and $a\in G_v$,
\begin{equation}\label{eq:sw}
 \abs{\sum_{\substack{n\sim N\\(n,h)=1}}
           \alpha_n\Delta_v(n,a)}
            \ll_D \tau(h)^{B'} N(\log N)^{-D}.
\end{equation}
\end{thm}

For $QR=x^{1/2+\delta}$ with $\delta\ge0$, $R=x^\rho$,
$\rho\ge1/10$, it suffices to have fixed gaps in
\begin{equation}\label{eq:strip}
 \rho<\frac{245}{2442}-\frac{1273}{407}\delta,\qquad
   \frac12+3\delta-\rho<\log_xN<\frac12-3\delta .
\end{equation}
Indeed $2\log_x E=5\rho-1/2+15\delta$ and
$\log_x Z=2\delta$. The upper bound on $\rho$ also implies
$\delta<0.4/3819$, enough for $Z\le R^{0.003}$.
At $\delta=0.00005$, $\rho=0.100171$, one may thus take the
whole interval $0.39998\le\log_xN\le0.49984$.

Maynard \cite[Proposition~5.1]{May} obtains the range in $N$
with logarithmic margins, up to a divisor of size
$x^{1/10-3\delta}$ with a logarithmic loss. His Proposition~5.2
uses additional factors of the modulus to pass below $x^{2/5}$.
Theorem~\ref{th:away} uses power margins in $N$ and allows
two prime factors $q,r$ in \eqref{eq:strip}. Its gain in the
exponent of $R$ will be used twice. It puts the lower limit
on $N$ below $x^{2/5}$ and makes the remaining range of three
smooth variables accessible.

For shorter factors under a smoothness hypothesis on the
modulus see \cite[Theorem~1.1]{Dense}. With two prime
variables, Rakhmonov \cite[Theorem~1]{Rakh} studies a
different range. His class is a common even integer $N$
varying with the scale, the modulus is squarefree and
the coefficients on its two factors are separated.

\subsect{A model case}
Take $R$ just above $x^{1/10}$ and $QR$ just above $\sqrt x$.
After dispersion and two applications of Cauchy--Schwarz,
four inverse phases on moduli near $R$ have to be summed
over a common class. The four frequencies $\hh$ of the first
Poisson summation have length about $K$ when $Z$ is close
to one. The four indices $\bk$ of a second Poisson summation
have length about $R/K$. The common sum is a Kloosterman
sum with two arguments $C(\hh),J(\bk)$ linear in these indices.
Bounding each sum individually incurs the factor $R^2/\sqrt Q$
in $E$. This is precisely where a restriction near the tenth
power occurs.

When $K$ is appreciably smaller than $\sqrt R$, the $\bk$ box
has volume larger than $\sqrt Q$. A fourth moment over a pair
of opposite indices followed by completion is effective.
When $K$ is appreciably larger, the $\hh$ box serves instead.
At $K$ near $\sqrt R$ neither volume suffices on its own.
Here we average over an integer $y$ and take the fourth
moment along classes modulo $y$. Its two differences are
multiples of $y$. The same $y$ can then be used to translate
all four coordinates. We will apply the stratification
theorem of Fouvry, Kowalski, Michel and Sawin
\cite[Theorem~2.4]{FKMS} to a product of four translates.
It is important that the scale in that theorem also
multiplies the differences.

There is a second problem. With arbitrary residue classes,
$J$ may send many points of its box to one residue. We average
the local weights over a short part of its kernel. This leaves
the common factor unchanged and decreases a quadratic norm
of the matrix of weights. The trace norm stays bounded by
convexity. Their joint use compensates for the repeated values
of $J$ in the fourth moment.

\subsect{Equal lengths}
For $M,N$ close to $\sqrt x$ we use a different reduction.
Two pairs of variable divisors with the same quotient of
projections give a square with two row frequencies and two
column frequencies. We again use a fourth moment along
classes modulo $y$. Here both linear forms can have arbitrary
unit coefficients, even with the large modulus fixed.
An elementary addition argument controls each divisor of
that modulus. We keep all pairs, taking a square root separately for each
quotient. The bound on the number of quotients is used to
sum the costs of rare arrays. The most frequent arrays are
estimated uniformly.

Sections~\ref{sec:moment}--\ref{sec:shifts} give the common
estimates. Sections~\ref{sec:disp}--\ref{sec:join} prove
Theorem~\ref{th:away}. Sections~\ref{sec:centre}--\ref{sec:match}
treat equal lengths. The last two sections pass to primes.
We recall the dispersion steps of \cite{May,Div} and the
local Fourier calculation related to \cite{Bal,Dil}.
The proof of Theorem~\ref{th:main} does not require the
distribution theorems of those earlier preprints by the author.

\subsect{Conventions}
Write $e(t)=\exp(2\pi i t)$ and $e_q(t)=e(t/q)$.
A quotient inside $e_q$ uses an inverse modulo $q$.
Stars on residue sums restrict them to units.
The symbol $\les$ allows $x^\eps$ for every $\eps>0$,
with a constant depending on $\eps$. All sizes are polynomial
in $x$. In the local problem at the centre one may take
$x=R$. Factors of the form $C^{\omega(n)}$ with $C$ fixed
and $\omega(n)$ the number of distinct prime divisors are
included in this convention. The powerful part of $p$ is
$p_*=\prod_{\pi^j\parallel p,\,j\ge2}\pi^j$ with $\pi$ prime.
We allow $p_*\le x^\xi$ and frequency cutoffs enlarged by
$x^\xi$ for an arbitrarily small fixed $\xi>0$. In estimates
using $\les$ we then allow an additional $x^{O(\xi)}$.
We choose $\xi$ after all fixed power gaps used in those
estimates. The small conductor cutoff in \eqref{eq:bilin}
will be chosen last.

\section{A moment for four translates}\label{sec:moment}

Use the real sums
\[
  K_p(a,b)=p^{-1/2}\st_{w\bmod p} e_p(a/w+bw),
                 \qquad \Kl_p(z)=K_p(1,z).
\]
Here $p$ need not be prime. At $p=1$ the value is one.
We have $K_p(a,b)=K_p(b,a)$, and if either argument is a
unit this is $\Kl_p(ab)$. We use the Weil bound
\begin{equation}\label{eq:weil}
       |K_p(a,b)|\le \tau(p)(a,b,p)^{1/2}
\end{equation}
and the bound $(a,p)/\sqrt p$ when $b=0$, from the Ramanujan
sum formula. If $(d,m)=1$, the Chinese remainder theorem gives
\[
 K_{dm}(a,b)=K_d(a/m,b/m)K_m(a/d,b/d).
\]
In particular the argument of a factor $\Kl_\pi$ at a prime
$\pi$ in a squarefree modulus is scaled by a unit.

Let $D$ be the list $(0,a,b,a+b)$, retaining repetitions. For a
squarefree modulus $m$ and $s\in G_m$ put
\[
         B_{r,s}(w)=\prod_{\delta\in D}
                              \Kl_m\big(s(r+w+\delta)\big).
\]
Our moment will average in $r,s$ simultaneously.
It is related to the type I argument of
\cite{KMS,FKMS}. The factor $s$ multiplies the translates
as well as the variable. We give the geometric step for
this family explicitly.

\begin{lem}\label{lem:strata}
Let $\pi$ be an odd prime with $\pi\nmid ab$. There are
closed sets $X_4\subset X_3\subset\mathbb A^8_{\F_\pi}$
of bounded total degree, of dimensions at most $4,6$
respectively, such that
\[
 \abs{\sum_{r\bmod\pi}\st_{s\bmod\pi}
                       \prod_{i=1}^{8} B_{r,s}(w_i)}
  \ll
    \begin{cases}
       \pi &\text{outside }X_3,\\
       \pi^{3/2}&\text{outside }X_4,\\
       \pi^2&\text{everywhere}.
    \end{cases}
\]
The bounds, including the degree bounds, are absolute.
\end{lem}

\begin{proof}
Use the rank two Kloosterman sheaf with its weight zero
normalisation on $\mathbb G_m$, extended by zero at the
origin. Take a nontrivial additive character of $\F_\pi$
and use its composition with the trace on every finite
extension $k$. The trace function $K$ on $k$ is real and,
off zero, is the normalized Kloosterman sum up to sign.
The normalization can be taken by a constant twist with
Frobenius eigenvalue $\pi^{-1/2}$ before extending by zero.
Denote by $\Sigma(\mathbf w,k)$ the sum in the lemma
made with $K$ over $k$, and put $Q=|k|$.

We check the moment hypothesis of \cite[Theorem~2.4]{FKMS}.
Interchanging the variables as in \cite[Lemma~8.2]{FKMS} gives
\begin{equation}\label{eq:switch}
 \sum_{\mathbf w\in k^8}|\Sigma(\mathbf w,k)|^4
    =\sum_{(r_j,s_j)\in k\times k^\times,\ 1\le j\le4}
      \abs{\sum_{w\in k}\prod_{j=1}^4\prod_{\delta\in D}
                        K\big(s_j(w+r_j+\delta)\big)}^8 .
\end{equation}
Whenever an affine map in this list occurs with odd
multiplicity the inner sum is $O(\sqrt Q)$.
Here is the extension-field detail in using
\cite[\S3.2 and Corollary~3.3]{FKM}. The geometric
monodromy group is $\mathrm{Sp}_2=\mathrm{SL}_2$ and the
projective automorphism group is trivial. These properties
are geometric, so they also distinguish the pullbacks by
distinct affine maps over $k$. On their common lisse open set
the Goursat--Kolchin--Ribet criterion as in \cite[\S2]{FKM}
gives the product of the geometric groups for the distinct
maps. On a factor occurring an odd number of times, the
central element $-1$ acts by $-1$ on the tensor product.
Thus there are no geometric coinvariants. Deligne's estimate
in the form \cite[Theorem~2.2]{FKMS} now gives the bound.
There are a bounded number of missing points and the
conductors are bounded.

At least one element $\delta_0$ of $D$ has odd multiplicity.
If $a+b\ne0$ take zero, and otherwise take $a$.
If all the affine maps have even multiplicity, for each $j$
one of the maps from a different $j'$ must agree with the
one given by $j,\delta_0$. Join the two indices. Along an
edge $s_j=s_{j'}$ and $r_j-r_{j'}\in D-D$. There are no
isolated vertices and hence at most two components.
For each graph, fixing one pair per component and the
differences along a spanning forest leaves $O(Q^4)$ choices.
With the trivial bound for these sums, \eqref{eq:switch}
is $O(Q^8 Q^4+Q^4 Q^8)=O(Q^{12})$.

On $\mathbb A^1\times\mathbb G_m\times\mathbb A^8$ take
the tensor product of the pullbacks by
$(r,s,\mathbf w)\mapsto s(r+w_i+\delta)$ for all $i,\delta$.
Its derived direct image with compact supports under projection
to $\mathbf w$ has trace $\Sigma(\mathbf w,k)$ on every
extension, by the trace formula. As in the proof of
\cite[Proposition~9.2]{FKMS}, this is a complex mixed of
integral weights. No upper bound of zero on the weights
of the direct image is needed. The input sheaf has bounded
complexity, also after extension by zero. The number of
operations and the degrees and dimensions of the maps are
bounded. For instance, embed the factor $\mathbb G_m$
by $ss'=1$ in the affine plane, so that the maps above
are restrictions of polynomial maps of bounded degree.
The estimates for the six operations in
\cite[Theorem~6.8 and Proposition~6.21]{QST} bound the
complexity independently of $\pi,a,b$.

Apply \cite[Theorem~2.4]{FKMS} with moment parameter $2$
and exponent $12$. The closed loci for weights at least
$3,4$ have dimensions at most $12-2\cdot3$ and $12-2\cdot4$
and bounded total degrees. Outside them the bounds are
$O(Q)$ and $O(Q^{3/2})$, respectively. On the prime field
returning to the classical sum at zero changes at most
$32$ values of $r$ for each $s$, at total cost $O(\pi)$.
The signs cancel since the products have even length.
\end{proof}

\section{Linear images of boxes at a squarefree modulus}\label{sec:boxes}

Let $m$ be squarefree, $C$ a linear form modulo $m$ in
$j$ variables and $\cV=\prod_i V_i$ with $V_i$ positive
integers. For $d\mid m$ put
\[
  M_d(C;\bv)=\#\{\bx\in\Z^j: |x_i|\le V_i,\ C(\bx)=0\bmod d\},
      \qquad
  \Gamma=\max_{d\mid m}\frac{d^{1/4}M_d(C;\bv)}{\cV},
\]
where $\bv=(V_i)$. A prescribed value of $C$ modulo $d$ on
$\prod_i[1,V_i]$ has at most $M_d(C;\bv)$ preimages, by
subtracting one of them. More generally, enlarging all the
radii by a fixed factor costs a bounded factor in such estimates.
Cover the larger box by a bounded number of boxes of coordinate
diameters at most $V_i$ and subtract a point in each.

\begin{lem}\label{lem:box}
For $B_{r,s}$ of Section~\ref{sec:moment} let
\[
 F(r,s)=\max_{\mathcal R\subseteq\prod_i[1,V_i]}
                \abs{\sum_{\bx\in\mathcal R\cap\Z^j}B_{r,s}(C(\bx))}
\]
where $\mathcal R$ ranges over products of intervals. Then
\begin{equation}\label{eq:box}
         \sum_{r\bmod m}\st_{s\bmod m} F(r,s)^8
                 \les m(ab,m)\Gamma^8\cV^8 .
\end{equation}
The number $j$ of coordinates is fixed.
\end{lem}

\begin{proof}
First bound the sum, over lists of eight vectors $\bx_i$
in the whole box, of the absolute values of the coefficients
\[
            \sum_{r\bmod m}\st_{s\bmod m}
                                \prod_{i=1}^{8}B_{r,s}(C(\bx_i)).
\]
They factor over the primes. The unit scale from the Chinese
remainder theorem can be absorbed in $s$. At $\pi\mid 2ab$ a
trivial bound costs $O(\pi^2)$. At every other prime,
Lemma~\ref{lem:strata} gives three bounds of the form
$O(\pi^{1+c_\pi/4})$, on sets of codimension at least
$c_\pi=0,2,4$ respectively in the \emph{eight scalars}
$C(\bx_i)$. We may sum the three majorants on the whole
space and the two indicated closed sets. We explain why the
constraints cost at least the extra factors $\pi^{c_\pi/4}$
simultaneously.

We use successive sections as in \cite[Lemma~3.24]{Xu}.
For a box at a single prime see also \cite[Lemma~2.3]{KMS}.
Fix the same order of the eight positions at all primes.
At a prime $\pi$ choose a geometric irreducible component
of the indicated set. Given a prefix of scalar values,
we have an irreducible component of the slice by this prefix.
If the next coordinate is constant there, mark that position
as constrained. It has at most one possible value.
Otherwise, prescribing a value lowers the dimension by at
least one on every nonempty component of the next slice.
Choose one such component and continue. Its degree and the
number of choices are bounded by the previous degree, by
B\'ezout. Hence at least $c_\pi$ positions are constrained.

For clarity, number the components at each step for every
possible prefix. Before counting the lists, fix the constrained
positions and the successive component numbers at each
prime, discarding a prefix when the instructions cannot be
followed. The components themselves may depend on the prefix.
There are at most $O(1)^{\omega(m)}$ such instructions in all.
At position $i$ let $d_i$ be the product of primes at which
that position is constrained. Given the earlier vectors,
the Chinese remainder theorem gives $x^{o(1)}$ choices of
$C(\bx_i)$ modulo $d_i$. Thus the number of lists is
\[
       \les \Gamma^8\cV^8\prod_i d_i^{-1/4}
        \le \Gamma^8\cV^8\prod_{\pi\mid m,\ \pi\nmid 2ab}
                                           \pi^{-c_\pi/4}
\]
up to the same loss. This proves the claimed bound for
the sum of absolute coefficients, since the product of
the extra factors at the bad primes divides $2(ab,m)$.

To take the maximum, pad each interval by zeros to a power of
two and use a dyadic decomposition. Each subinterval is a
union of at most two dyadic intervals per scale. For a fixed
tuple of scales the dyadic boxes are disjoint in vector
space. So are the sets of eight vectors all in the same one
of those boxes as the box varies. The sum of their eighth
moments is therefore bounded by the same sum of absolute
coefficients. The powers of logarithms from the number of
scales and H\"older's inequality are admissible.
\end{proof}

\section{Two matrix estimates}\label{sec:norms}

For a rectangular complex matrix $A$, let $\|A\|_j$ be the
$\ell^j$ norm of its singular values. We use $j=1,2,4$,
the trace norm, the Hilbert--Schmidt norm and the fourth
Schatten norm. For the entrywise pairing, with or without
conjugation, and a finite positive measure, we have
\begin{equation}\label{eq:sch}
 \EE|\langle D,K\rangle|\le
  (\EE\|K\|_4^4)^{1/4}
  (\EE\|D\|_2^2)^{1/4}
  (\EE\|D\|_1)^{1/2}.
\end{equation}
This follows from the trace inequality for singular values,
$\|D\|_{4/3}\le\|D\|_2^{1/2}\|D\|_1^{1/2}$ and H\"older.
A rank one matrix has trace norm equal to the product of the
Euclidean norms of its two vectors. A convex average of such
matrices retains this upper bound in the mean, while the
Hilbert--Schmidt norm may decrease.

\subsect{Completion of a rectangle}
Let $p$ have powerful part $p_*$ and let $B$ be a linear
form in $j\ge2$ variables with unit coefficients modulo $p$.
Write $\bx\in[-\bv,\bv]$ for $|x_i|\le V_i$, $V_i\ge1$,
$\cV=\prod_i V_i$. Use the first and last positions for
the rows and columns. For a weight $D(\bx)$ let $D_0$
be its matrix at fixed intermediate positions divided by
$\sqrt{V_1 V_j}$. Average over the intermediate positions
with divisor $\prod_{1<i<j}V_i$. Put
\[
           D_2=\EE\|D_0\|_2^2=\frac1{\cV}\sum_{\bx}|D(\bx)|^2,
                     \qquad D_1=\EE\|D_0\|_1 .
\]
We allow real radii, using only integer points.

\begin{lem}\label{lem:completion}
For $c\bmod p$ and $d=(c,p/p_*)$,
\begin{equation}\label{eq:completion}
 \frac1{\cV}\abs{\sum_{\bx\in[-\bv,\bv]}D(\bx)K_p(c,B(\bx))}
 \les \sqrt d\,D_2^{1/4}D_1^{1/2}
 \left(\frac1{V_1}+\frac1{V_j}
       +\frac{\sqrt{pd}}{\cV} M_p(B;\bv)\right)^{1/4}.
\end{equation}
\end{lem}

\begin{proof}
Put $m=p/(p_*d)$. Open the factor modulo $p_*d$ in
additive characters of $B$ with sum of absolute coefficients
at most $\sqrt{p_*d}$. These characters are products of
unitary diagonal multipliers in the two positions, times
a scalar of modulus one. They preserve both norms.
At the remaining squarefree modulus the kernel is
$\Kl_m(\alpha B(\bx))$ for some unit $\alpha$.
Use \eqref{eq:sch} with this kernel divided by $\sqrt{V_1 V_j}$.

Expand $\tr(KK^*)^2$, meaning the trace of the square.
The two differences $a,b$ of the row and column positions
satisfy $|a|\le2V_1, |b|\le2V_j$. The normalization is
$1/(\cV V_1 V_j)$. Terms with $ab=0$ cost
$\les 1/V_1+1/V_j$. For the others the four corners give a
function of $B(\bx)$ whose normalized Fourier coefficients
modulo $m$ are
\[
                   \les ((ab,m)/m)^{1/2}.
\]
Indeed the two increments are units times $a,b$.
At every odd prime not dividing $ab$, some element of the
four shifts has odd multiplicity. Apply
\cite[Corollary~3.3]{FKM}, also for the zero Fourier
coefficient. The same rectangle estimate is in
\cite[Lemma~4.7]{Irving}. At the remaining primes use Weil
termwise. The mean of $(ab,m)^{1/2}$ on the nonzero
differences costs $x^{o(1)}$, by summing on multiples of
divisors for each difference separately.

For fixed differences the domain of $\bx$ is a product of
intervals. If the coefficients of $B$ are $b_i$, the
completion costs, apart from the Fourier bound,
\begin{equation}\label{eq:fejer}
 \sum_{v\bmod m}\prod_i
          \min(3V_i,\,\|v b_i/m\|_{\R/\Z}^{-1})
                    \les m M_m(B;\bv).
\end{equation}
In fact each minimum is bounded by a constant times a sum
of Fej\'er kernels
$D^{-1}|\sum_{a=1}^D e(a\theta)|^2$ over powers of two
$1\le D\le 4V_i$. Use a $D$ comparable to the minimum
with $D\|\theta\|_{\R/\Z}\le1/2$, or $D=1$. The Fourier
coefficients of each kernel are nonnegative and at most
one. Orthogonality counts a fixed enlargement of the kernel
box, which suffices by the observation of
Section~\ref{sec:boxes}. Finally $M_m\ll(p/m)M_p$ by
lifting classes to $p$. As $p/\sqrt m=\sqrt{p p_*d}$,
the stated bound follows.
\end{proof}

\subsect{Averaging over repeated values}
Let $C$ and $J$ be linear forms in $\hh,\bk$, respectively,
with unit coefficients modulo $p$.
Take boxes of radii $H_i,U_i$ of volumes measured by
$\cH=\prod H_i$, $\cU=\prod U_i$.
Whenever a kernel depends on $\bk$ only through $J(\bk)$,
we may replace a weight $W$, extended by zero, by
\begin{equation}\label{eq:mov}
   D(\hh,\bk)=\frac1L\sum_{\bz\in\mathcal Z}
                   W(\hh,\bk+\bz),\qquad
   \mathcal Z\subseteq\{\bz:|z_i|\le U_i,\ p\mid J(\bz)\},
          \quad L=|\mathcal Z|>0 .
\end{equation}
Allow $|k_i|\le2U_i$ with the original normalization.
This is an exact change of variables, including when a
condition on $(J,p/p_*)$ is present. We use
\begin{equation}\label{eq:mass}
       \cD=\frac1{\cH\cU}\sum_{\hh,\bk}|D(\hh,\bk)|^2.
\end{equation}
The same $\cD$ will occur in two uses of \eqref{eq:sch},
once with two positions of $\bk$ and once with two
positions of $\hh$.

\section{A common multiplier for the differences and the shifts}
\label{sec:shifts}

Keep $C,J$ as in \eqref{eq:mov}, writing $c_i$ for the
coefficients of $C$ in $j\ge2$ variables. Fix $d\mid p/p_*$
and set $m=p/(p_*d)$. Let $\Omega$ be any subset of the
doubled $\bk$ box on which $(J(\bk),p/p_*)=d$. Put
\[
  \tau_\Omega=|\Omega|/\cU,\quad L_J=M_p(J;\bu),\qquad
  H_-=\min_i H_i,\quad T_i=H_i/Y .
\]
Choose $1\gap Y$ and positive integers $V_i$ with $4YV_i\le H_i$.
Let $\Gamma$ be as in Section~\ref{sec:boxes} for $m,C,(V_i)$.
Suppose that a nonzero integral linear form $C_0$ with
polynomially bounded coefficients has the property
\begin{equation}\label{eq:lift}
 |v_i|\le100YH_i,\quad C(\bv)=0\bmod m
                     \quad\Longrightarrow\quad C_0(\bv)=0 .
\end{equation}
We will use both an integral form of small height and an
integral form constructed from a short vector. Write
$M=M_m(C;(20H_i)_i)$.

Choose $y\sim Y$ coprime to $p$, $\bk\in\Omega$,
intermediate coordinates $h_2,\ldots,h_{j-1}$, and residue
classes of $h_1,h_j$ modulo $y$. Restrict to these classes
in the two remaining positions of the $\hh$ box. Define
the matrix
\[
 K_0(h_1,h_j)=\frac{\vartheta(\hh)}{\sqrt{T_1T_j}}
                \Kl_m\big(\alpha J(\bk)C(\hh)\big),
 \qquad
 \vartheta=1\quad\text{or}\quad\vartheta=\ind_{C_0\ne0},
\]
where $\alpha\in G_m$ is fixed. Let $\EE$ denote uniform
averaging over these $y$, and summation over the other
choices divided by $\cU(\prod_{1<i<j} H_i)Y^2$. In particular
the divisor for residue classes is $Y^2$ for every $y$.

\begin{lem}\label{lem:shifts}
With this measure,
\begin{equation}\label{eq:shifts}
 \EE\|K_0\|_4^4\les
      \frac{Y}{H_-}
    +\tau_\Omega^{7/8}\Gamma
         \left(\frac{M L_J p}{Y\cH\cU}\right)^{1/8}.
\end{equation}
\end{lem}

\begin{proof}
Expand the trace and sum over the two residue classes.
The four points of the rectangle are
\[
   \hh+y(\epsilon_1 z_1\be_1+\epsilon_j z_j\be_j),
     \qquad \epsilon_1,\epsilon_j\in\{0,1\},\quad
                               |z_i|\le2T_i\quad(i=1,j).
\]
Here $\be_i$ are coordinate vectors. The divisor for the
sum over $\hh,z_1,z_j$ is
$\cH T_1T_j$, since $Y^2 T_1T_j=H_1 H_j$.
There is no further weight in $y$. Terms with $z_1z_j=0$
cost $\les Y/H_-$ by \eqref{eq:weil}, since $J$ is a unit
modulo $m$ and $\tau_\Omega\ll1$.

Fix the two nonzero differences. Translate the base $\hh$
by $y\bx$ and average over $1\le x_i\le V_i$. The new
base lies in $|h_i|\le10H_i$. The four integer nonvanishing
conditions, when present, may now be dropped at cost
$\les 1/H_-$ by fixing all but one coordinate of nonzero
coefficient in $C_0$. We can also omit the new bases with
$C_0(\hh)=0$ at the same cost. For fixed $y,\hh$ the four
box conditions on the translates cut out a product of
intervals in $\bx$. The product of the four sums is
$B_{r,s}(C(\bx))$ with
\[
   r=C(\hh)/y,\quad s=\alpha J(\bk)y,\qquad
           a=c_1 z_1,\quad b=c_j z_j\pmod m .
\]
Thus $a,b$ are independent of $y$ and $(ab,m)=(z_1 z_j,m)$.

Let $\nu(r,s)$ count the triples $\hh,y,\bk$ giving $r,s$
in the enlarged box, with $C_0(\hh)\ne0$. For
$\mathcal N=Y\cH\tau_\Omega\cU$ we have
\begin{equation}\label{eq:mult}
   \sum\nu\ll\mathcal N,\qquad
          \sum\nu^2\les \mathcal N M L_J p/m .
\end{equation}
Indeed, equality of $r$ gives $C(\hh y'-\hh' y)=0\bmod m$,
hence $C_0(\hh)y'=C_0(\hh')y$ by \eqref{eq:lift}.
For given $\hh,y$ this leaves $O((C_0(\hh),y))$ choices
of $y'$. Summing this gcd over $y$ costs $\les Y$ by
summing on multiples of divisors of $|C_0(\hh)|$.
For each $y'$ we return to the congruence for $C$,
which has at most $M$ choices of $\hh'$.
The prescribed value of $J(\bk')$ modulo $m$ lifts to
$p/m$ values modulo $p$, with $O(L_J)$ choices each.

By inclusion-exclusion there are $\gg Yx^{-o(1)}$ usable
$y$. Apart from the errors already estimated, the normalized
contribution at these differences is bounded by
\[
 \frac{x^{o(1)}}{Y\cH\cU\cV}
       \left(\sum\nu\right)^{3/4}
       \left(\sum\nu^2\right)^{1/8}
       \left(\sum_{r\bmod m}\st_{s\bmod m} F(r,s)^8\right)^{1/8}
\]
by H\"older, with $F$ from Lemma~\ref{lem:box}.
Insertion of \eqref{eq:box} and \eqref{eq:mult} gives the
second term of \eqref{eq:shifts} times $(z_1 z_j,m)^{1/8}$.
Averaging over the nonzero differences absorbs this factor,
as in Lemma~\ref{lem:completion}.
\end{proof}

\subsect{Use with weights}
Take $D$ from \eqref{eq:mov} and restrict it to the same
two residue classes, dividing by $\sqrt{T_1 T_j}$, to form
$D_0$. Summing over the residue classes proves
$\EE\|D_0\|_2^2\le\cD$. Suppose also that
\begin{equation}\label{eq:trace}
                 \EE\|D_0\|_1\les 1/d .
\end{equation}
For fixed units $\beta,\gamma\bmod p$ we obtain
\begin{align}
 &\frac1{\cH\cU}\abs{\sum_{\hh}\sum_{\bk\in\Omega}
    \vartheta(\hh)D(\hh,\bk)K_p(\beta C(\hh),\gamma J(\bk))}
       \notag\\
 &\hspace{12mm}\les \cD^{1/4}
  \left\{\left(\frac{Y}{H_-}\right)^{1/4}
    +\tau_\Omega^{7/32}\Gamma^{1/4}
        \left(\frac{M L_J p}{Y\cH\cU}\right)^{1/32}\right\}.
                                                        \label{eq:amp}
\end{align}
Here the sum in $\hh$ runs over its original box.
In fact expanding the factor modulo $p_*d$ into additive
characters costs $\le\sqrt{p_*d}$. For each term the
characters can be put in $D_0$ without changing its norms.
The factor modulo $m$ is the kernel above, with a fixed
unit $\alpha$. Apply \eqref{eq:sch}, \eqref{eq:trace}
and Lemma~\ref{lem:shifts}. This proves \eqref{eq:amp}.
One may always use $\les\cD^{1/4}$ instead, by bounding
$\|K_0\|_4$ by $\|K_0\|_2$ and using \eqref{eq:weil}.
The latter version needs no hypothesis \eqref{eq:lift}.

\section{Dispersion with a conductor cutoff}\label{sec:disp}

We begin the proof of Theorem~\ref{th:away}. The exponents in
\eqref{eq:away} imply that $Q,M,N$ are bounded below by
fixed positive powers of $x$. Indeed $Q\gg R^{4-4/245}$,
$N=QK$ and $N\gap QR/Z^2\le\sqrt x$. We use the first
dispersion steps of \cite[\S11]{May} and \cite{Div}, keeping
the conductor projection on the zero frequency.

\subsect{Weights on residue classes}
Let $L=x^\kappa$. For a unit $a\bmod\ell$ write $z(b)=U_L(b,\ell,a)$
for $b\in G_\ell$. Then
\begin{align}
 U_L(n,\ell,a)&=\st_{b\bmod\ell} z(b)\ind_{n\equiv b\bmod\ell},
        &\st_{b\bmod\ell}|z(b)|&\le1+L\tau(\ell),\notag\\
 \st_{b\bmod\ell}z(b)\chi(b)&=\ind_{\cond\chi>L}\chi(a)
                 &&(\chi\bmod\ell).                         \label{eq:z}
\end{align}
For the inequality count characters by conductor. The last
equality follows since conjugation preserves the conductor.

We first reduce to squarefree $r$ coprime to $q$. There
are $O(\sqrt H)$ powerful integers up to $H$, by writing them
as $i^2 j^3$, so the number of $\ell\ll QR$ with powerful part
above $x^\xi$ is $\ll QRx^{-\xi/2}$. The absolute convolution
on each reduced class is $\ll (x/\ell)x^{o(1)}$, by counting
products and their divisors. Thus the loss in \eqref{eq:bilin}
is $O(x^{1+\kappa-\xi/2+o(1)})$ including multiplicities.
For the remaining moduli move to $q$ every power in $r$ of a
prime dividing the powerful part of $qr$. One may keep one
representation per modulus and pay $x^{o(1)}$ for multiplicities.
After dyadic subdivision and enlargement of the nonnegative
sum we use the same letters for the new lengths. They change
by factors $x^{O(\xi)}$. All fixed gaps persist for small
enough $\xi$ and the weak inequality for $Z$ is used below
with a possible factor $x^{O(\xi)}$.

Choose maximizing classes $a_{q,r}$ and coefficients
$|c_{q,r}|\le1$ absorbing the phases of the inner sums.
Cauchy--Schwarz in $q,m$ bounds the square of the sum by
$QMx^{o(1)}$ times
\begin{equation}\label{eq:disp}
 \sum_{q,m}\psi(m/M)
 \abs{\sum_{\substack{r\sim R\\n\sim N}}^{\dagger}
       c_{q,r}\alpha_n U_L(mn,qr,a_{q,r})}^2 ,
\end{equation}
where the dagger means $r\sim R$ with the above restrictions
and $n\sim N$. The fixed nonnegative smooth function $\psi$
is supported on $[1/2,3]$ and majorizes $\ind_{[1,2]}$.
We need a power saving over $MN^2/Q$ in \eqref{eq:disp}.
Expand the square and then both projections into classes
$b_i$ modulo $qr_i$, for $i=1,2$. Write
\[
 r_0=(r_1,r_2)\asymp R_0,\quad r_i=r_0s_i,\quad
 p=qr_0\asymp P=QR_0,\quad U=R/R_0,\quad k=N/P=K/R_0 .
\]
Use dyadic ranges starting at one. Thus $s_i\asymp U$,
$(s_1,s_2)=(p,s_1s_2)=1$. The conditions $mn_i\equiv b_i\bmod ps_i$
require
\begin{equation}\label{eq:compat}
   n_1/b_1\equiv n_2/b_2\equiv w\bmod p,\qquad
                  (w,p)=(n_i,s_i)=1 .
\end{equation}
They then specify one class of $m$ modulo $ps_1s_2$.

\subsect{Large common divisors}
Let $0<\lambda$ be small compared with the gaps in
\eqref{eq:away}. Discard $R_0\ge Kx^{-\lambda}$ as follows.
For fixed $q,r_i,b_i$ the solutions $(n_1,n_2)$ in
\eqref{eq:compat} are in a lattice of determinant $p$.
If there are two independent vectors, the count is $\ll N^2/P$.
Indeed the covering radius is $O(N)$ by rounding coordinates
in their span, so disjoint fundamental Voronoi cells around
the points fit in a disc of radius $O(N)$. This gives
$\ll (N^2/P)(1+M/(PU^2))$ triples. Otherwise the pairs lie on
one primitive integral direction, say $n_i=jv_i$. Now $jm$ is
specified modulo $ps_1s_2$, since $v_i$ is a unit at $ps_i$.
Factoring $jm$ gives $\ll x^{o(1)}(1+NM/(PU^2))$ triples.
Sum over the $O(PU^2)$ choices, use the mass bound of
\eqref{eq:z} twice, and divide by $MN^2/Q$. The result is
\[
 \ll x^{2\kappa+o(1)}
       \left(\frac{ZK}{R_0^2}+\frac1{R_0}
                            +\frac1K+\frac Z{R_0N}\right),
\]
which suffices for small $\kappa$ since $Z\gap K$.
Henceforth $P\le Nx^{-\lambda}$.

\subsect{Zero frequency}
Poisson summation in $m$ gives the factor
$M\widehat\psi(0)/(ps_1s_2)$ on \eqref{eq:compat} for the
zero frequency, with
$\widehat\psi(t)=\int\psi(v)e(-tv)\dd v$.
Expand the compatibility in characters of $p$.
Lifting such a character to either $ps_i$ preserves its
conductor. Thus summing both weights in \eqref{eq:z}
leaves exactly
\[
 \frac1{\ph(p)}\sum_{\substack{\chi\bmod p\\\cond\chi>L}}
 \ov{\chi(a_{q,r_1})}\chi(a_{q,r_2})
 A_{s_1}(\chi)\ov{A_{s_2}(\chi)},\qquad
 A_s(\chi)=\sum_{\substack{n\sim N\\(n,s)=1}}\alpha_n\chi(n)
\]
before the Poisson factor and the $c$ coefficients.
Uniformly in $s$,
\begin{equation}\label{eq:zerols}
 \sum_{p\asymp P}\frac1{\ph(p)}
          \sum_{\substack{\chi\bmod p\\\cond\chi>L}}
      |A_s(\chi)|^2\ll x^{o(1)}N(P+N/L).
\end{equation}
Indeed, write $p=dt$ with $t$ the primitive conductor.
Fix $d$ and impose $(n,ds)=1$ in the coefficients.
The multiplicative large sieve \cite[Chapter~7]{IK} for
$t\asymp T$ gives $\ll x^{o(1)}N(N+T^2)/(dT)$.
Sum over $d$ and dyadic $T$. Since $p$ has at most
$x^{o(1)}$ representations, Cauchy--Schwarz in $p,\chi$
followed by summation over $s_1,s_2$ gives a relative cost
$\ll x^{o(1)}(P/N+1/L)/R_0$. Here there has been no loss
of a power of $L$, of a power of the powerful part, or of
a frequency truncation factor.

\subsect{Nonzero frequencies}
For these we may use the mass bound of \eqref{eq:z} twice.
More explicitly, normalize each weight by an upper bound
for its total variation, then take two independent lists of
classes drawn according to the absolute weights, adding a zero
coefficient for missing mass. The phases go into the two lists
of coefficients. It suffices to treat arbitrary fixed lists
with coefficients bounded by one and to absorb
$x^{2\kappa+o(1)}$ in the final saving.

Truncate the Poisson frequency at
$0<|h_0|\ll x^\xi PU^2/M\ll x^\xi Zk$.
All the frequency truncations below have error smaller than any
fixed negative power by smoothness, choosing the decay order
depending on $\xi$. Write
\[
 d_i=(h_0,s_i),\quad s_1=d_1t,\quad s_2=d_2u,\quad
 h_0=d_1d_2 h .
\]
Assume $d_1\le d_2$ by symmetry. Use a single sign and a
dyadic interval for $h$. Then
\begin{equation}\label{eq:sizes}
 t\asymp A=\frac R{R_0d_1},\quad u\asymp B=\frac R{R_0d_2},
 \quad |h|\asymp H\les \frac{Zk}{d_1d_2},\qquad H\gap B .
\end{equation}
The last assertion follows from $Z^2K\gap R$. All three
lengths are $\gg1$ in nonempty sums. The factor
$\widehat\psi(Mh/(ptu))$ separates into interval weights
by partial summation, since all mixed derivatives in
scaled variables are bounded on a dyadic box. Extract
$O(M/(PU^2))$ from the prefactor and separate its other
factors as well. The intervals may depend on $q,r_0$.

At fixed $q,r_0,d_1,d_2$ the Chinese remainder theorem
now gives sums of the form
\begin{align}
 \res_3={}&\sum_{t,u,h} c_t c'_u c''_h
   \st_{w\bmod p} e_p\left(\frac{h}{tu w}\right)
   \sum_{\substack{n_1\sim N,\ n_1\equiv b_t w\bmod p\\(n_1,d_1t)=1}}
      \alpha'_{n_1} e_t\left(\frac{a_t h}{u n_1}\right)
       \notag\\
 &\hspace{35mm}\times
   \sum_{\substack{n_2\sim N,\ n_2\equiv b'_u w\bmod p\\(n_2,d_2u)=1}}
      \beta'_{n_2} e_u\left(\frac{a'_u h}{t n_2}\right).
                                                        \label{eq:s3}
\end{align}
Here $b_t,b'_u$ are $b_1,b_2$ modulo $p$ and $a_t,a'_u$
are $b_1/p,b_2/p$ modulo $t,u$. The factors $d_1,d_2$
have cancelled from the three phases. The labels $t,u$ are
squarefree and $(t,u)=(tu,pd_1d_2)=(h,tu)=1$.
All coefficients have modulus at most one after rescaling
by $x^{o(1)}$. Single-variable restrictions are included
in the coefficients. Write $\EE_p=P^{-1}\sum_{q,r_0}$
over allowed pairs in this range. We need
\begin{equation}\label{eq:t3}
                  \EE_p|\res_3|\gap Pk^2 R_0 AB .
\end{equation}
Indeed $Pk^2R_0=N^2/Q$, and $\sum_{d_1,d_2}AB\les U^2$.
Multiply by $P$ and by $M/(PU^2)$ and then take $\kappa$
sufficiently small for the projection losses.
\subsect{Restoring the principal comparison}
We record here why the projected estimate implies the second
assertion of Theorem~\ref{th:away}. Ignore multiplicities
of the moduli at first. For $1\le T\le L$ the contribution
from characters of conductor in $(T,2T]$ is bounded by
\begin{align}
 &\sum_{\ell\le x}\frac1{\ph(\ell)}
   \sum_{\substack{\chi\bmod\ell\\T<\cond\chi\le2T}}
   \abs{\sum_{n\sim N}\alpha_n\chi(n)}
   \abs{\sum_{m\sim M}\beta_m\chi(m)}
      \notag\\
 &\hspace{12mm}\ll(\log x)^{O(1)}x
     \left(\frac1T+\frac1{\sqrt M}+\frac1{\sqrt N}
                               +\frac T{\sqrt x}\right).    \label{eq:ls}
\end{align}
Write $\ell=dt$ with $t$ the conductor and include
coprimality to $d$ in both sequences. By Cauchy--Schwarz
and the multiplicative large sieve the cost at fixed $d$ is
\[
      \ll (\log x)^{O(1)}
                \frac{\sqrt{MN(T^2+N)(T^2+M)}}{T\ph(d)} .
\]
Summing gives \eqref{eq:ls}. Use this above $(\log x)^B$
for large enough $B$. For $1<t\le(\log x)^B$, sum
\eqref{eq:sw} against the primitive character with $h=d$.
The resulting bound $\ll_D t\tau(d)^{B'}N(\log x)^{-D}$
and the trivial divisor moment bound for $\beta$ suffice
after summing with $1/\ph(dt)$, taking $D$ last. The
same proof works with $\alpha,\beta$ interchanged.

To restore multiplicities, the full discrepancy with $U_1$
at $\ell\asymp QR$ is
$\ll(x/\ell)(\tau(\ell)\log x)^{O(1)}$ by the divisor bound
on the convolution and \cite[Lemma~10.9]{May} with shift
zero, applied on each reduced class. Thus Cauchy--Schwarz
between the unweighted estimate with arbitrary logarithmic
saving and the trivial bound weighted by $\tau(\ell)^{2C}$
allows any fixed power $\tau(\ell)^C$. For polynomial savings
with the projection the multiplicity costs only $x^{o(1)}$.

\section{Removing the two coefficient sequences}\label{sec:sep}

In \eqref{eq:s3} we have $k\ge x^\lambda$. For a label
$t$ and its corresponding $b_t$ put
\[
  F_t(w,z)=\sum_{\substack{n\equiv b_t w\bmod p\\(n,t)=1}}
                        \chi(n/N)e_t(z/n),
\]
with $\chi$ a fixed smooth nonnegative majorant of
$\ind_{[1,2]}$ supported on $[1/2,3]$. Use $b'_u$ for a
label $u$ on the other side. With $D=(t,z)$ and $T=t/D$,
\begin{equation}\label{eq:F}
 |F_t(w,z)|\les\min(k,\sqrt T+k/T),\qquad
       \sum_{w\bmod p}|F_t(w,z)|^2\les P(k+k^2/T^2).
\end{equation}
Indeed,
\begin{equation}\label{eq:local}
 F_t(w,z)=\frac{N}{p\sqrt t}
   \sum_{\ell\in\Z}\widehat\chi\left(\frac{\ell N}{pt}\right)
         K_t(z,\ell/p)e_p(\ell b_t w/t).
\end{equation}
Truncate at $|\ell|\ll x^\xi t/k$. These frequencies are
distinct modulo $p$ since $R\gap Q$. The unnormalized sum
$\sqrt t K_t$ costs at most $D$ at zero and
$\les\sqrt T(\ell,D)$ otherwise, by the Ramanujan and
Weil bounds on the coprime factors $D,T$.
Use $\sum_{0<|\ell|\le V}(\ell,D)^i\ll V\tau(D)D^{i-1}$
for $i=1,2$ and Parseval. The bound by $k$ follows by counting.

\subsect{First separation}
At fixed $t,n_1$ the class $w$ in \eqref{eq:s3} is determined.
Cauchy--Schwarz in these two variables gives
$|\res_3|^2\ll NA\res_4$, where we have dropped $(n_1,d_1)=1$
after squaring and majorized the interval by $\chi$.
For the two copies $u,h$ and $v,j$, put
\[
 \Delta=hv-ju,\quad D=(\Delta,t),\quad T=t/D,\qquad
 V_{u,c}(w)=\sum_{\substack{n\sim N,\ n\equiv b'_u w\bmod p\\
                                (n,d_2u)=1}}
                     \beta'_n e_u(a'_u c/n).
\]
Writing $\lambda_{u,h}=c'_u c''_h$, the expansion is
\begin{equation}\label{eq:s4}
 \res_4=\sum_{u,v}\st_{w\bmod p}
  \sum_{t,h,j}\lambda_{u,h}\ov{\lambda_{v,j}}\,
   F_t\left(w,\frac{a_t\Delta}{uv}\right)
   e_p\left(\frac{\Delta}{tuv w}\right)
      V_{u,h/t}(w)\ov{V_{v,j/t}(w)} .
\end{equation}
In this expression $t$ runs over the allowed labels.
Both copies obey the coprimalities in \eqref{eq:s3}.
By Cauchy--Schwarz in the average, \eqref{eq:t3} follows from
\begin{equation}\label{eq:t4}
                 \EE_p\res_4\gap P k^3 R_0^2 A B^2 .
\end{equation}
Orthogonality gives
\begin{equation}\label{eq:V}
        \sum_{w\bmod p}\sum_{c\bmod u}|V_{u,c}(w)|^2
                                        \ll P k(B+k)
\end{equation}
since the pairs are congruent modulo $pu$ and carry a factor $u$.

If $\Delta=0$, the fractions $h/u=j/v$ are reduced, hence
$h=j,u=v$. For fixed $u,c=h/t\bmod u$ there are $O(HA/B)$
choices of $h,t$ since $A\ge B$. Use $|F_t|\ll k$ and
\eqref{eq:V}. Relative to \eqref{eq:t4} the cost is
\[
  \ll\frac{H}{k R_0^2 B}(1+k/B)
        \les\frac ZR+\frac{Z^2 K^2}{R^2}\gap1
\]
by \eqref{eq:sizes}, including $d_1d_2\les Zk$.

Suppose $\Delta\ne0$, $T\le k^{2/3}$ and $D\asymp D_0$.
Then $|F_t|\les kD_0/A$ by \eqref{eq:F}.
For fixed $u,c=h/t\bmod u$ we have $\les H^2 A/D_0$
choices of $h,j,t,v$. When $D_0\le B$ choose $h,j$,
then $t$ in one class modulo $u$, then $D\mid t$ and $v$
in one class modulo $D$ since $(h,t)=1$. When $D_0>B$ choose
$h,T$ and the nonzero integer $z=\Delta/D$ of modulus
$\ll HB/D_0$. Then $D\equiv h/(cT)$ and $v\equiv z/(cT)\bmod u$.
There are $O(1+D_0/B)$ choices of the pair $D,v$ and $j$ is
determined. Bound the product of the two $V$ factors by
the mean of their squared moduli. By symmetry and \eqref{eq:V}
the relative cost is
\[
       \les\frac{H^2}{k A R_0^2}(1+k/B)
                  \les Z^2 K/R\gap1 .
\]
Thus we can keep $\Delta\ne0$ and $T>k^{2/3}$ and fix a
dyadic interval $D\asymp D_0$.

\subsect{Second separation}
Expand the two $V$ factors with integers $n_2,n_3$.
Cauchy--Schwarz in $u,v,w,n_2,n_3$ costs $O(B^2Pk^2)$
in the square, as each class contains $O(k)$ integers.
Keep $(n_2,u)=(n_3,v)=1$ in the sum of squares, discard
coprimality at $d_2$, and majorize the intervals smoothly as
before. Calling the result $\res_5$, it suffices to prove
\begin{equation}\label{eq:t5}
             \EE_p\res_5\gap P k^4 R_0^4 A^2 B^2.
\end{equation}
Use primes for the second copy $t',h',j'$ and set
\begin{align}
  \hh&=(h,j,h',j'), &
 (D_1,D_2,D_3,D_4)&=(\Delta,\Delta',ht'-h't,jt'-j't), \notag\\
 C=C(\hh)&=t'D_1-tD_2=vD_3-uD_4 .                    \label{eq:C}
\end{align}
For each tuple the summand is a coefficient of modulus at
most one times
\begin{align}
 \cW={}&\st_{w\bmod p}e_p\left(\frac{C}{tt'uv w}\right)
    F_t\left(w,\frac{a_t D_1}{uv}\right)
    \ov{F_{t'}\left(w,\frac{a_{t'}D_2}{uv}\right)}\notag\\
 &\hspace{22mm}\times
    F_u\left(w,\frac{a'_uD_3}{tt'}\right)
    \ov{F_v\left(w,\frac{a'_vD_4}{tt'}\right)} .      \label{eq:four}
\end{align}
At fixed labels, before the condition $C\ne0$ the restrictions
and coefficients factor between $(h,j)$ and $(h',j')$.

\subsect{The integer diagonal}
When $C=0$ the reduced denominators in
$\Delta/t=\Delta'/t'$ give $T=T'$.
Cauchy--Schwarz over $w$ on the first two factors in
\eqref{eq:four} costs $\les Pk$ by \eqref{eq:F}, since
$T>k^{2/3}$. Use $O(k)$ for each remaining factor.
Write $u=dU_1,v=dV_1$ where $d=(u,v)\asymp W_0$ and
$U_1,V_1\asymp B_0=B/W_0$. For some integer $a$ we have
\[
           hD'-h'D=U_1a,\qquad jD'-j'D=V_1a.
\]
If $a=0$, coprimality gives $h=h',D=D'$, whence $t=t',j=j'$.
The relative cost in \eqref{eq:t5} is
$\les H^2/(k A R_0^4)\les Z^2K/R\gap1$.
Otherwise, choose $d,U_1,V_1,h,j$, then
$D\mid hV_1-jU_1\ne0$ since $(D,d)=1$. There are
$O(HD_0/B_0)$ choices of $a\ne0$. The first relation fixes
$D'$ modulo $D$ since $(h,D)=1$, so there are $O(1)$
choices of $D'\asymp D_0$. This fixes $h',j'$.
Finally choose $T$ in $O(A/D_0)$ ways. The count is
\[
 \les W_0 B_0^2 H^2 (HD_0/B_0)(A/D_0)=ABH^3 .
\]
The relative cost is now
$\les H^3/(k R_0^4 AB)\les Z^3 K^2/R^2\gap1$.
This completes the proof on the integer diagonal.

\section{Five Kloosterman sums}\label{sec:outer}

We have reached $C\ne0$ in \eqref{eq:four}, as an integer.
Use the four squarefree labels
\[
        (a_1,a_2,a_3,a_4)=(t,t',u,v),\qquad (tt',uv)=1 .
\]
They are coprime to $p$, with no further disjointness
required. From now on $a_i$ denotes a modulus.
Apply \eqref{eq:local} four times and sum over $w$.
In $\cW/p$ this gives
\[
              p^{-1/2}K_p(bC,J(\bk)),\qquad
                  J(\bk)=\sum_{i=1}^4 b_i k_i\bmod p ,
\]
where $b=1/(tt'uv)\bmod p$ and the $b_i$ are units
coming from the four additive characters, with signs.
These units do not depend on $\hh$. Here $k_i$ denotes the
Fourier index at $a_i$, distinct from the length $k$.
The remaining four factors, apart from the smooth weights
and the scalars $N/(p\sqrt{a_i})$, are
\[
                        K_{a_i}(\xi_i D_i,\gamma_i k_i)
\]
for fixed units $\xi_i,\gamma_i\bmod a_i$. Put
$U_i=x^\xi a_i/k$, changing by absolute constants if needed
for the truncation, and $\cU=\prod U_i$.
Below $\EE$ denotes the sum over $q,r_0,t,t',u,v$ divided
by $PA^2B^2$. The loss in replacing $q,r_0$ by $p$ in
a nonnegative upper bound depending just on $p$ and the
labels is at most $x^{o(1)}$.

\subsect{Zero indices}
The sum of absolute Fourier coefficients at $a_i$ for
$k_i\ne0$ is $\les\sqrt{a_i}$, by \eqref{eq:weil} and
summing $(k_i,a_i)^{1/2}$ over nonzero multiples of divisors.
At zero the cost is $\ll k(D_i,a_i)/a_i$.
For $i=1,2$ the whole series costs $\les\sqrt A$ as
$T,T'>k^{2/3}$ in \eqref{eq:F}, using its proof.
For the common sum one may pay $\les(C,p)^{1/2}$
and average this over $p$ first, at cost $\les1$ because
$C\ne0$ and all the remaining majorants are independent of $p$.

Suppose that one of the last two indices vanishes. Use the
whole series bounds at $t,t'$. At fixed $t,t',\hh$ with
$D_3D_4\ne0$, averaging the zero index bounds independently
over $u,v$ costs $\les k/B$ at each vanishing index.
If $D_3=0$, then $t=t',h=h'$ by coprimality.
The possible loss $O(B)$ is absorbed by the proportion
$O(1/(AH))$, and $D_4\ne0$ because $C\ne0$.
The case $D_4=0$ is symmetric. If both last indices are
nonzero and one of the first two vanishes, average the
latter over its label for $\les k/A$ since $D_1D_2\ne0$.
With
\begin{equation}\label{eq:cost}
                  \cX=(H/K)^4 AB/\sqrt P
\end{equation}
the total relative to \eqref{eq:t5} is therefore
\[
 \les\cX\frac k{B^{3/2}}\left(1+\frac k{B^{3/2}}\right)
   \les E\frac K{R^{3/2}}\left(1+\frac K{R^{3/2}}\right)\gap1.
\]
Here $k/B^{3/2}=(K/R^{3/2})R_0^{1/2}d_2^{3/2}$ and
$\cX=E(H/(ZK))^4/(R_0^{5/2}d_1d_2)$.

\subsect{All indices nonzero}
Omit empty boxes. The remaining estimate needed for
\eqref{eq:t5} is
\begin{equation}\label{eq:outer}
             \cX\,\EE|\cB|\gap1,\qquad
 \cB=\frac1{H^4\cU}\sum_{\substack{\hh,\bk\\C(\hh)\ne0}}
                       K_p(b C(\hh),J(\bk))W(\hh,\bk),
\end{equation}
where
\begin{equation}\label{eq:W}
 W(\hh,\bk)=w_1(h,j)w_2(h',j')
   \prod_{i=1}^4\psi_i(k_i)K_{a_i}(\xi_iD_i,\gamma_i k_i).
\end{equation}
The $w_i$ are bounded by one and vanish unless both
coordinates are nonzero and of modulus at most $H$.
We have taken $H$ as the upper endpoint of the dyadic
range. The $\psi_i$ are supported in $0<|k_i|\le U_i$
with bounded supremum and total variation after extension
by zero. Indeed these weights come from $\widehat\chi$.
The restrictions before \eqref{eq:four} have exactly the
required separation, including the cutoffs on $D,D'$.
The four scalars in \eqref{eq:local} multiplied by $\cU$
cost $\les AB$. Since $k^4R_0^4=K^4$ the normalization
is \eqref{eq:cost}. At fixed $j,h'$ the factors in
\eqref{eq:W} separate between $h$ and $j'$. At fixed
$\hh$ they separate in all four $k_i$. Both facts will
be used after translations of $\bk$.

By \eqref{eq:weil}, averaging $(C,p)^{1/2}$ over $p$
and $(a_i,k_i)^{1/2}$ over $k_i\ne0$ gives
$\EE|\cB|\les1$. Thus we may assume
\begin{equation}\label{eq:small}
 R_0d_1d_2\les R^{0.0021},\qquad
 H\ge ZK R^{-0.0021},\qquad R^{3.983}\le Q\le R^{4.025}.
\end{equation}
Indeed $4(0.0021)>2/245$ and
$4(0.003)+2-4.025/2<0$. These reductions and all strict
numerical bounds below leave room for the $x^{O(\xi)}$
losses. Use exponents to base $R$,
\begin{align*}
 z&=\log_R Z,& e&=\log_R E,& a&=\log_R K,\\
 c_0&=\log_R(ZK/H),& \lambda&=\log_R R_0,& f&=\log_R(d_1d_2).
\end{align*}
The symbol $\lambda$ has been reassigned.
Up to the arbitrarily small losses our relations are
\begin{align}
 0\le\lambda+f&\le c_0\le0.0021,&
  z&\le0.003,&245 e+36z&<2,\notag\\
 \log_R\cX&=e-4c_0-\tfrac52\lambda-f,&
 \log_R H&=a+z-c_0, \notag\\
 \log_R P&=4+8z-2e+\lambda,&
 \log_R\cU&=4(1-a)-2f.                                  \label{eq:exp}
\end{align}
The strict inequality in the first line has a fixed margin.

\section{Correlations along the kernel of the second form}
\label{sec:corr}

Apply \eqref{eq:mov} to \eqref{eq:W}. We always choose
$\mathcal Z$ before $\hh$ is summed, and write
$L_J=M_p(J;\bu)$ for the full size. For one coordinate drop
subscripts, put $b=a_i,U=U_i,\gamma=\gamma_i$ locally,
and set
\[
 I(w,s)=\frac1U\sum_l\psi(l+s)\ov{\psi(l)}
       K_b(w,\gamma(l+s))\ov{K_b(w,\gamma l)} .
\]
This is $\les1$ by Cauchy--Schwarz, \eqref{eq:weil} and
$\sum_{0<|l|\le U}(l,b)\les U$. Two more estimates will
be used for $0<|s|\le2U$.
\begin{lem}\label{lem:corr}
For squarefree $b$ and $\gamma\in G_b$ one has
\begin{align}
  |I(w,s)|&\les \frac{(s,b)}b+
                    (w,b)^{1/2}\frac{\sqrt b}U ,             \label{eq:c1}\\
 \frac1b\sum_{w\bmod b}|I(w,s)|^2
             &\les\frac1U+\sqrt{(s,b)/b}.                   \label{eq:c2}
\end{align}
\end{lem}

\begin{proof}
Before weighting, the normalized Fourier coefficient in $l$
at frequency $n$ is, by orthogonality, a complete sum divided
by $b$ with phase
\[
             \frac{w}{y}-\frac{w}{y-n/\gamma}+\gamma s y
                  \pmod b
\]
on the set where both denominators are units, using the
Fourier sign giving this difference. At zero this is a
normalized Ramanujan sum. For $n\ne0\bmod b$ its modulus is
$\les b^{-1/2}(n,b)^{1/2}(w,b)^{1/2}$. Indeed at primes not
dividing $nw$ the rational function has two simple poles
and the Weil bound applies. Elsewhere use the trivial bound.
By partial summation, the weight at $0<|n|\le b/2$ costs
$\ll b/(U|n|)$ after normalization. The sum of
$(n,b)^{1/2}/|n|$ is $\les1$ by divisors. This proves
\eqref{eq:c1}.

For \eqref{eq:c2} open the square with indices
$l,l+s,l',l'+s$. At each prime $\pi\mid b$ the normalized
complete average of the four factors in $w$ is bounded by
\begin{equation}\label{eq:zeroindices}
      \ll \pi^{-1/2}(\pi,s(l-l'))^{1/2}(\pi,s,l,l') .
\end{equation}
For four nonzero indices modulo an odd prime use
\cite[Corollary~3.3]{FKM} on the four dilations if
$\pi\nmid s(l-l')$, and Weil otherwise. Indeed the four
dilations cannot all have even multiplicity in the former
case. The prime $2$ costs a bounded factor. For $j=1,2$
indices zero modulo $\pi$, the terms with $w\ne0$ cost
$O(\pi^{-j/2})$ by Ramanujan and Weil. The term $w=0$
costs $O(\pi^{j-3})$ including the divisor $\pi$ of the
average. Three zero indices imply four, in which case
the cost $O(\pi)$ is covered by the last gcd in
\eqref{eq:zeroindices}. The common unit scales in Chinese
remaindering preserve these cases.

Put $g=(s,b)$. On $l=l'$ the product of \eqref{eq:zeroindices}
costs $\les(l,g)$ and $l\ne0$, giving $\les1/U$ after
summation. Off that diagonal the product is at most
\[
 \les\sqrt{g/b}
      \sum_{d\mid(l,l',g)}\ \sum_{e\mid(l-l',b/g)} d\sqrt e .
\]
Since $(d,e)=1$ there are $O((U/d)(U/(de)))$ pairs for
fixed divisors, by counting nonzero $l$ and nonzero
$l-l'$. Summing proves \eqref{eq:c2}.
\end{proof}

\subsect{From one coordinate to the four weights}
In \eqref{eq:mass} expand the square at fixed $\hh$ with
two translations $\bz,\bz'$. The doubled box contains
both supports, so after shifting indices the inner
average is a product of four $I_i(\xi_iD_i,z_i-z'_i)$
times $|w_1 w_2|^2$. For equal translations the contribution
to $\cD$ is $\les1/|\mathcal Z|$. Otherwise keep the first
coordinate of nonzero difference, bounding all others
by $\les1$. This gives
\begin{equation}\label{eq:mass2}
       \cD\les 1/|\mathcal Z|+\cD',\qquad \cD'\ge0 ,
\end{equation}
where $\cD'$ can be taken as the average of the retained
absolute correlations over $\hh$ with nonzero coordinates
and over different translations with denominator $|\mathcal Z|^2$.

When $a\le0.45$ and $L_J>R^{0.1}$ subdivide the translation
box into $\lceil R^{0.019}\rceil$ pieces per coordinate.
Use as $\mathcal Z$ the kernel points in a most populated
subbox. Its size is $\gg R^{0.024}$. The summation lengths
$U_i$ in the correlations are unchanged, but
$0<|s|\ll U_iR^{-0.019}$ at the retained coordinate. In
\eqref{eq:c1} the first term is $\les R^{-0.019}$ since
$U_i/a_i\les1/k$. In the second term $U_i\gtrsim R^{0.5479}$
up to the allowed losses. For $D_i\ne0$, the factor
$(D_i,a_i)^{1/2}$ costs $\les1$ on average over $a_i$, a
label absent from $D_i$. For $D_i=0$ the proportion is
$\les1/(HB)$, by counting equal nonzero products using the
divisor bound. Use $|I|\les1$ there. Thus on this part
\begin{equation}\label{eq:smallmass}
                         \EE\cD\les R^{-0.019}.
\end{equation}
In all such restricted averages we keep the original divisor.

When $0.45\le a\le0.51$, use the full kernel.
For the first coordinate, let $r_t(w)$ count pairs $h,j$
with $|h|,|j|\le H$ and $hv-ju\equiv w\bmod t$. Then
\begin{equation}\label{eq:repr}
 \frac1{AB^2}\sum_{t,u,v}\sum_{w\bmod t}r_t(w)^2
                            \les H^2+H^4/A .
\end{equation}
For two pairs, if $(h_1-h_2)v-(j_1-j_2)u\ne0$ count $t$
by divisors, giving the second term. If both differences
are zero the first term suffices. For the other equalities
of products there are $\les HB$ choices of differences and
labels $u,v$, and $O(H^2)$ choices of the original pairs,
giving $\les H^3/B\ll H^2$ after normalization.
The second coordinate is identical, and the last two
interchange $A,B$. Multiplication by $\xi_i$ permutes the
classes. Cauchy--Schwarz over classes, \eqref{eq:c2} and
\eqref{eq:repr} therefore give, with $U_-=\min U_i$,
$U_+=\max U_i$,
\begin{equation}\label{eq:middmass}
 \EE\cD'\les
 \left\{(1+A/H^2)(1/U_-+\sqrt{U_+/B})\right\}^{1/2}
                      \les R^{-0.058}.
\end{equation}
In fact $H\ge R^{0.4479}$, $B\ge R^{0.9979}$ and
$R^{0.4879}\le U_-\le U_+\le R^{0.55}$ up to the allowed
losses. The last exponent before rounding is at most
$(0.1042-0.22395)/2$. The bounds in both applications
allow the translation set, weights and units to depend
on the labels and on $p$. One can sum the four upper
bounds for the retained coordinate after discarding all
restrictions on the labels not needed for those bounds.

\section{Joining the two ranges of frequencies}\label{sec:join}

\subsect{The kernel of the first form}
For $C$ in \eqref{eq:C} let $M_0$ count the integer zeros
in the box of radius $100H$. For $0<\theta<1/2$ we have
\begin{align}
 \EE M_0^\theta&\les (1+H^3/(AB))^\theta,\notag\\
 \EE M_p(C;(H)_i)^\theta
                     &\les(1+H^3/(AB)+H^4/P)^\theta .      \label{eq:m0}
\end{align}
To see this write $t=e_1 T,t'=e_1 T'$ and $u=dU,v=dV$
with $(T,T')=(U,V)=1$. If $D_1=0$ then $D_2=0$, giving
$O((1+Hd/B)^2)$ choices. Similarly $D_3=D_4=0$ gives
$O((1+He_1/A)^2)$ choices. Take the power $\theta$
before summing. The moments of the two gcds of order
$2\theta$ are bounded by summing $\sum_{n\ge1}n^{2\theta-2}$,
and $H\ll B\le A$.

Otherwise
\[
  hT'-h'T=Ul,\qquad jT'-j'T=Vl,\qquad
                   0<|l|\ll HAd/(Be_1).
\]
Choose $e_1,d,U,V,h,j$, then $T\mid hV-jU\ne0$.
For given $l$ the relations determine $T'$ modulo
$T/(T,h,j)$ if consistent. This gives $O((h,j))$
choices, with $(0,j)=|j|$ and $(0,0)$ excluded.
Then $h',j'$ are fixed. The gcd sum is $O(H^2\log(2H))$.
For $e_1\asymp E_1,d\asymp D$ the count is
\[
    \les E_1D(B/D)^2 H^2\,HAD/(BE_1)=ABH^3 .
\]
Concavity proves the first assertion. For nonzero $C$
sum over its divisors $p\asymp P$ first, at cost $\les1$
before division by $P$, and apply concavity again.

\subsect{The rectangle in the second indices}
Fix $\hh$ with $C\ne0$, let $d=(C,p/p_*)$ and first
use the weight $W$ without translation. For the matrix
on $k_1,k_4$ at fixed $k_2,k_3$, both $D_2$ and $D_1$
of Lemma~\ref{lem:completion} are $\les1$. Indeed the
matrix has rank at most one by \eqref{eq:W}. The square
of each local factor is $\les(k_i,a_i)$ on nonzero
indices and has bounded mean up to the allowed losses.
For $D$ in \eqref{eq:mov} the same trace bound holds
by convexity on the doubled box, and the second moment is
bounded by
$\cD_\hh=\cU^{-1}\sum_\bk |D(\hh,\bk)|^2$.
The doubled box has kernel size $O(L_J)$.
Consequently the normalized inner sum in \eqref{eq:outer}
with the translated weight is bounded by
\begin{equation}\label{eq:dual}
 \les d^{5/8}\left\{\left(\frac1{U_-}+
              \frac{\sqrt P L_J}{\cU}\right)\cD_\hh\right\}^{1/4}.
\end{equation}
The same formula applies without translation with
$\cD_\hh\les1$. The mean of $d$ over the labels, $p$
and $\hh$ with $C\ne0$ is $\les1$ by divisors.

If $a\le0.45$ and $L_J\le R^{0.1}$, use \eqref{eq:dual}
without translation. The exponent of
$\cX^4\sqrt P R^{0.1}/\cU$ is at most
$3e+4z+0.1-2+4a<-0.06$ by \eqref{eq:exp}.
Also $U_-\ge R^{0.5479}$ up to the allowed losses.
For $L_J>R^{0.1}$, use \eqref{eq:smallmass} and
Cauchy--Schwarz directly in \eqref{eq:outer} after
translation. The average of $|K_p|^2$ there is $\les1$ by
\eqref{eq:weil} and averaging $(C,p)$ over $p$.
This gives $\EE|\cB|\les R^{-0.0095}$ on this part,
sufficient since $e<2/245$.

For $0.45\le a\le0.51$, \eqref{eq:mass2} and
\eqref{eq:middmass} give $\EE|\cB|\les R^{-0.025}$ by
the same argument when $L_J>R^{0.05}$. On the remainder
they give
\begin{equation}\label{eq:ld}
                              \EE L_J\cD\les1 .
\end{equation}
Use \eqref{eq:dual} with the full translation set.
H\"older in the outer variables and $\hh$ absorbs $d^{5/8}$
and $(L_J\cD_\hh)^{1/4}$, as $5/8+1/4<1$.
We obtain
\begin{equation}\label{eq:gaink}
     \EE|\cB|\les
                   \left(\frac1{U_-}+\frac{\sqrt P}{\cU}\right)^{1/4}
\end{equation}
on this remainder. In particular there is no loss from
the size of the kernel of $J$.

\subsect{Divisors of the second argument}
To work in $\hh$, take $d=(J(\bk),p/p_*)$.
For $d>R^{0.02}$ use the original weight. The sum at $d$
is a normalized Ramanujan sum, whence
\[
                |K_p(bC,J)|\les (C,p)/\sqrt d .
\]
Insert $R^{-0.01}$ and drop the restriction on $\bk$.
Averaging $(C,p)$ for $C\ne0$ then suffices. For smaller
$d$ and $a\le0.75$ we use
\begin{equation}\label{eq:dgcd}
 \frac1{\cU}\sum_{\substack{0<|k_i|\le U_i\\d\mid J(\bk)}}
              \prod_i(k_i,a_i)^{1/2}\les 1/d .
\end{equation}
Indeed $U_1\ge d^3$ as $U_-\ge R^{0.2479}$ up to losses.
Fix the other three coordinates and sum over divisors
$v\mid(k_1,a_1)$. For $v\le U_1/d$ the class modulo $d$
and $v\mid k_1$ cost $O(1/(vd))$ after normalization,
since $(v,d)=1$. For larger $v$ ignore the class and use
$k_1\ne0$. After the weight $\sqrt v$ this costs
$\les\sqrt{d/U_1}\le1/d$. Average the other factors.
The estimate is unchanged for translated weights on the
doubled box since translations preserve $J$.

\subsect{The rectangle in the first frequencies}
For $a\ge0.51$ and $d\le R^{0.02}$ put back $C=0$, at cost
$\les\sqrt d M_0/H^4$ times the product of gcd factors in
\eqref{eq:dgcd}. Use Lemma~\ref{lem:completion} at fixed
$\bk$ on $h,j'$ with the other two frequencies fixed in
the matrix. The weights separate between those positions,
so $D_2^{1/4}D_1^{1/2}$ is at most the same product up to
the allowed losses. The cost of the restored terms is
included by changing $M_p$ by an absolute factor, since
$M_0\ll M_p(C;(H)_i)$ by covering and $M_0/H^4\ll1$.
For $a\le0.75$ sum by \eqref{eq:dgcd}, which absorbs
$d^{5/8}$, and for $a>0.75$ pay $R^{0.02\cdot5/8}$.
By \eqref{eq:m0} this gives
\[
 \EE|\cB|\les R^{0.0125\ind_{a>0.75}}
     \left\{\frac1H+\frac{\sqrt P}{H^4}
              \left(1+\frac{H^3}{AB}+\frac{H^4}{P}\right)
                                               \right\}^{1/4}
\]
for the small $d$ part. Indeed the different exact gcd
values cost only a divisor factor. Here
$\log_R(\cX^4\sqrt P/H^4)\le3e+2-4a<-0.015$,
$\sqrt P/(AB)\les R^{0.019}$ and $H\ge R^{0.5079}$
up to losses. For $a>0.75$ the first exponent is below
$-0.97$. This proves \eqref{eq:outer} in the stated range.
\subsect{Using the common multiplier}
It remains to complement \eqref{eq:gaink} in
$0.48\le a\le0.51$, with $L_J\le R^{0.05}$. For each
$d\le R^{0.02}$ use \eqref{eq:amp} with the translated
weight, $\Omega$ the exact gcd set in the doubled box, and
\[
  V_i=V=\left\lceil (C_*P)^{1/16}\right\rceil,\qquad
             Y=H/(4V).
\]
Here $C_*$ is a fixed upper bound on $p/P$.
Take $C_0=C$ as an integral form and keep $\ind_{C_0\ne0}$
in the kernel. We have $H\ge R^{0.4779}$,
$V\les R^{4.0271/16}$ and $dYHAB\gap P$, so
\eqref{eq:lift} holds and $M\le M_0$. The normalized count
$\tau_\Omega$ is $\ll1/d$ by choosing $k_1$ last.
For each translation the matrix in $h,j'$ on the two
residue classes is of rank at most one, with trace norm
$\les\prod_i(k_i+z_i,a_i)^{1/2}$ when none of the
translated indices vanish, and zero otherwise. Indeed the
two classes contain $O(H/Y)$ points each, and this is
the scale used in the denominator of $D_0$. By convexity
and \eqref{eq:dgcd} we obtain \eqref{eq:trace}.

Uniformly for these $d$ we can use the maximum defining
$\Gamma$ over \emph{all} divisors of $p$. We claim
\begin{equation}\label{eq:mg}
             \EE M_0^\theta+\EE\Gamma^\theta\les1
                            \qquad(0<\theta<1/2).
\end{equation}
The first bound follows from \eqref{eq:m0} since $H^3\ll AB$.
In $\Gamma$, vectors with $C=0$ contribute $O(M_0)$
since $V^4\ge p^{1/4}$. For the other vectors majorize
the maximum by a sum over divisors $l$ and count $p$
multiples of $l$ first. At fixed labels this costs
\[
 \ll\frac1{V^4}\sum_{\substack{|v_i|\le V\\ C(\bv)\ne0}}
                     \sum_{l\mid C(\bv)} l^{1/4-1}\les1 .
\]
This proves \eqref{eq:mg}. By \eqref{eq:ld} and H\"older,
\[
      \EE\cD^{1/4}\Gamma^{1/4}M_0^{1/32} L_J^{1/32}\les1 ,
\]
since $\cD^{1/4}L_J^{1/32}\le(\cD L_J)^{1/4}$ and
$1/4+2(1/4+1/32)<1$. Summing \eqref{eq:amp} over the
divisors gives, on this part,
\begin{equation}\label{eq:gainh}
              \EE|\cB|\les V^{-1/4}
                       +\left(\frac{P}{Y H^4\cU}\right)^{1/32}.
\end{equation}

\subsect{The overlap}
The terms with $1/U_-$ and $1/V$ in \eqref{eq:gaink}
and \eqref{eq:gainh} suffice throughout their respective
ranges. For the other terms, \eqref{eq:exp} gives
\begin{align*}
 \log_R(\cX^4\sqrt P/\cU)&\le3e+4z-2+4a,\\
 \log_R(\cX^{32}P/(Y H^4\cU))&\le
                        (239/8)e+(7/2)z+1/4-a
\end{align*}
up to the allowed losses. In the second line the omitted
terms are $-123 c_0-(79-1/16)\lambda-30f$.
The first bound works up to $1/2-3e/4-z$, which is above
$0.48$. The second works above $1/4+(239/8)e+(7/2)z$.
Their overlap has length $(2-245e-36z)/8$, with a fixed
positive margin by \eqref{eq:away}. This proves
\eqref{eq:outer} in all cases, completing the proof of
Theorem~\ref{th:away}.

\section{Summing the contributions of different quotients}\label{sec:centre}

We now fix the large factor $q$. Write
\begin{align*}
 q&=R^\sigma,\qquad & K_N&=N/q=R^{1+n},& K_M&=M/q=R^{1+m},\\
 u&=-\tfrac12(n+m),& \mu&=n_++m_+,& b&=2-\sigma/2 ,
\end{align*}
where $v_+=\max(v,0)$. We use $m,n$ for exponents only
in this local argument. Assume
\begin{equation}\label{eq:localrange}
 \begin{gathered}
  3.983\le\sigma\le4.001,\qquad |m|,|n|\le0.0021,\qquad
                       -0.00001\le u\le0.00051,\\
  \mu\le0.0016,\qquad b+4u+2\mu\le0.00817,\qquad
                                 30b+124u\le0.245 .
 \end{gathered}
\end{equation}
For squarefree $t$ and a unit $a_t\bmod t$ let
\begin{equation}\label{eq:centered}
 C_t(r,s)=\prod_{\pi\mid t}
        \left(\ind_{rs\equiv a_t\bmod\pi}
                 -\frac{\ind_{\pi\nmid rs}}{\pi-1}\right),
\end{equation}
with $\pi$ running over prime divisors. We also write
$C_{t,a_t}$ to specify the class.

\begin{prop}\label{prop:centre}
Fix $\zeta>0$. There are $\xi_0,c>0$ depending only on
$\zeta$ with the following property.
Assume \eqref{eq:localrange} and $q_*\le R^{\xi_0}$.
Let $\cT$ be any set of squarefree $t\sim R$ coprime to $q$.
For each $t\in\cT$ choose $a_t\in G_t$, $b_t\in G_q$.
If $\cB=\{b_t:t\in\cT\}$ satisfies
\begin{equation}\label{eq:budget}
        B=|\cB/\cB|\le R^{1-\mu-2u-\zeta},
\end{equation}
then for any complex coefficients of modulus at most one
the sum
\[
 S=\sum_{t\in\cT}\lambda_t
   \sum_{\substack{r\sim N,\ s\sim M\\rs\equiv b_t\bmod q}}
          \alpha_r\beta_s C_t(r,s)
\]
satisfies
\begin{equation}\label{eq:loc}
        |S|\ll_\zeta R^{1-u-c}\sqrt{MN}.
\end{equation}
\end{prop}

Since $qR=R^u\sqrt{MN}$, this is a power saving over
$MN/q$. The number of occurrences of each $b_t$ is arbitrary.
The proof occupies this section and the next four.
In these sections $\les$ uses $R$ as reference parameter
and allows $R^{O(\xi+\xi_0)}$, with $\xi,\xi_0$ sufficiently
small depending on $\zeta$. Notice that
$\mu+2u=(-m)_++(-n)_+\ge0$, so $B\le R$.

\subsect{The first square}
Take real smooth functions $\chi,\psi$ supported on $[1/2,3]$
and identically one on $[1,2]$. For $d\in G_q$ let
$A_t(d)$ have entries
$\chi(r/N)\psi(s/M)C_t(r,s)$ on rows
$r\equiv b_t/d$ and columns $s\equiv d\bmod q$.
We have
\begin{equation}\label{eq:op}
                    \|A_t(d)\|_{\op}\ll R^{\mu/2}.
\end{equation}
Indeed on a full set of residues at a prime the centered
permutation on units has norm at most one and the other
entries vanish. Tensor over primes, restrict, and repeat
rows and columns at most $O(1+K_N/t)$ and $O(1+K_M/t)$
times respectively. Each repetition costs at most the
square root of its multiplicity.

For $\eta\in G_q$ set
\[
 P_\eta=\{(t_1,t_2)\in\cT^2:b_2/b_1=\eta\},
             \qquad r_\eta=|P_\eta|,\qquad b_i=b_{t_i}.
\]
Cauchy--Schwarz in $r$, extending the coefficients by zero,
gives
\begin{equation}\label{eq:firstpair}
 \frac{|S|^2}{R^2 MN}\ll\frac1{qR^2}
       \st_{d\bmod q}\sum_\eta
        \norm{\sum_{P_\eta}\ov{\lambda_{t_1}}\lambda_{t_2}
                             A_{t_1}(d)^* A_{t_2}(\eta d)}_{\op}.
\end{equation}
Indeed in the expansion equality of row classes forces
the second column class to be $\eta d$. Each restriction
of $\beta$ to a column class has squared norm $O(M/q)$.
We keep all pairs, including $t_1=t_2$.

\subsect{The second square}
For each $\eta$ apply Cauchy--Schwarz in $d$ and majorize
the squared operator norm by the squared Hilbert--Schmidt
norm. Two pairs in $P_\eta$ form the array
\[
  \begin{pmatrix} t_1&t_2\\t_3&t_4\end{pmatrix},\qquad
  f_1=(t_1,t_2),\quad f_2=(t_3,t_4),\quad
  g_1=(t_1,t_3),\quad g_2=(t_2,t_4).
\]
Write $F=f_1 f_2$, $F'=g_1 g_2$ and let $G$ be the product
of the labels divided by their least common multiple.
For nonnegative functions of the array define
\begin{equation}\label{eq:measure}
 \cN(V)=\frac1{R^4}
    \left(\sum_{\eta\in G_q}
        \left(\sum_{\mathbf t\in P_\eta^2}V(\mathbf t)
                                     \right)^{1/2}\right)^2 .
\end{equation}
For $B_{ij}(d)=A_{t_i}(d)^* A_{t_j}(\eta d)$ set
\[
           Z=\frac1q\st_{d\bmod q}
                    \tr\big(B_{12}(d)B_{34}(d)^*\big).
\]
The coefficients on the labels are independent of $d$,
so in the expansion the sum over $d$ may be taken before
the absolute value. Thus
\begin{equation}\label{eq:goalcentre}
      \frac{|S|^4}{R^4(MN)^2}\ll\cN(|Z|).
\end{equation}
We will show $\cN(|Z|)\les R^{-4u-\min(\zeta,0.00002)}$,
which suffices, for instance with $c=\min(\zeta,0.00002)/8$.

\subsect{Uniform bounds and sparse sets of arrays}
The square root of $\cN$ is subadditive. We have
\begin{align}
  \cN(1)&\ll1,&
  \cN(V)&\le\frac{B}{R^4}\sum_\eta\sum_{\mathbf t\in P_\eta^2}V(\mathbf t),
                                                       \label{eq:rare}\\
  \cN(V^\alpha)&\le\cN(1)^{1-\alpha}\cN(V)^\alpha
                     &&(0<\alpha<1).                   \label{eq:interp}
\end{align}
Indeed $\sum_\eta r_\eta=|\cT|^2$, at most $B$ sets $P_\eta$
are nonempty, and H\"older applies both inside the sum and
over $\eta$. For a uniform bound only $\cN(1)$ is needed.
For a sparse set of arrays we use the second inequality
of \eqref{eq:rare}. Each array occurs for at most one $\eta$.
This will allow us to drop the constraint on the quotient
when the cost of the array can be estimated without it.

\section{The four local factors}\label{sec:edges}

Put $w=b_1/d$ and $\theta=b_3/b_1$.
In the trace the row classes are $w,\theta w$ and the
column classes are $b_1/w,\eta b_1/w$. The four entries
of the array connect the two row variables $r_1,r_2$
to the two column variables $s_1,s_2$. We use the word
edge for such an entry, and vertex for one of the variables.
Write $T_{ij}$ for the entry in position $i,j$.
The row periods $P_i$ and column periods $Q_j$ are the
least common multiples along the rows and columns, so
$P_1=t_1t_2/f_1$, $Q_1=t_1t_3/g_1$ and likewise for the others.
Define
\[
  H_i=R^\xi P_i/K_N,\qquad U_j=R^\xi Q_j/K_M,\qquad
             \cH=H_1H_2,\qquad\cU=U_1U_2.
\]
At this stage a radius may be smaller than one.

\subsect{Poisson summation on the four classes}
Let $\cA(\hh,\bk)$ be $(\prod t_i)^{3/2}$ times the
uniform average over $r_i\bmod P_i,s_j\bmod Q_j$ of
\[
  \prod_{i,j} C_{T_{ij}}(r_i,s_j)
         \prod_i e_{P_i}(h_i r_i/q)\prod_j e_{Q_j}(k_j s_j/q).
\]
Here each edge uses the class of its own label. Then
\begin{align}
  Z={}&\frac{(K_NK_M)^2}{\sqrt q\,(\prod t_i)^{3/2}}
           \sum_{\hh,\bk} W(\hh,\bk)
              \cA(\hh,\bk)K_q(C,J)+O(R^{-100}),              \label{eq:poisc}\\
  C={}&h_1/P_1+\theta h_2/P_2,\qquad
  J=b_1(k_1/Q_1+\eta k_2/Q_2)\pmod q .                        \label{eq:forms}
\end{align}
Indeed a row with class $z\bmod q$ and local residue
$v\bmod P_i$ gives by Poisson summation the factor
\[
 \frac{K_N}{P_i}\sum_{h_i\in\Z}
   \widehat{\chi^2}(h_iK_N/P_i)e_{P_i}(h_i v/q)e_q(h_i z/P_i).
\]
There is the corresponding formula for the columns.
The product of the four smooth transforms is $W$, with
frequencies truncated at $|h_i|\le H_i,|k_j|\le U_j$
by rapid decay. Summing over $w$ gives
$K_q(J,C)/\sqrt q=K_q(C,J)/\sqrt q$. Thus the linear
forms in \eqref{eq:forms} have unit coefficients with
no restrictions on $\eta,\theta$ other than invertibility.
With weight $W\cA/(FF')$ and denominator $\cH\cU$,
the prefactor in \eqref{eq:poisc} becomes
\begin{equation}\label{eq:bcost}
      R^{4\xi}\frac{(\prod t_i)^{1/2}}{\sqrt q}\les R^b .
\end{equation}

\subsect{Isolated edges}
Factor $\cA$ over primes using the Chinese remainder theorem.
At $\pi$, take the graph of all edges whose label is a multiple
of $\pi$. Each frequency at a vertex enters with a fixed
unit multiplier from the local phase. For an isolated edge,
meaning that both endpoints have degree one at $\pi$, the
factor including $\pi^{3/2}$ is
\begin{equation}\label{eq:isolated}
   L_\pi(\alpha h_i k_j),\qquad
   L_\pi(v)=\ind_{\pi\nmid v}
         \left(\Kl_\pi(v)-\frac1{\sqrt\pi(\pi-1)}\right)
\end{equation}
for a fixed unit $\alpha$. Indeed the first part of the
centered permutation gives a Kloosterman sum. The second
gives the product of two Ramanujan sums divided by
$\sqrt\pi(\pi-1)$. If one frequency vanishes, the two
parts cancel. When a prime belongs to two opposite edges
these are two isolated edges with independent local
variables. Thus \eqref{eq:isolated} applies separately to
both, even though the prime is the same.

\subsect{Adjacent edges}
The other possible components are a path with two or three
edges, or the whole cycle. On a path with $l$ edges expand
the local factor in additive characters of the frequencies,
using the original residue variables to index the terms.
The sum of absolute coefficients is
$\le\pi^{3l/2}(2/\pi)^l$ by summing leaves first in the
absolute values in \eqref{eq:centered}. For the cycle
bound one edge by one, obtaining $\ll\pi^3$. For the three
cases the local factors of $FF'$ are respectively
$\pi,\pi^2,\pi^4$. Thus $W\cA/(FF')$ is bounded by
$\les1$ and can be written as a linear combination of
products of isolated factors and separate functions of
each frequency bounded by one, with total absolute
coefficients $\les1$. In particular it separates between
the two row positions at fixed columns, and between the
two columns at fixed rows, with this total cost.

For a path of length two one has the additional pointwise
bound, after the local normalization by $\pi$ in $FF'$,
\begin{equation}\label{eq:path}
                         \ll \sqrt{(v,\pi)/\pi}
\end{equation}
where $v$ is the frequency at the central vertex. In fact
for a unit central residue $x$ the transform in a leaf is
\[
 \frac1\pi\sum_{y\bmod\pi} C_{\pi,a}(x,y)e_\pi(\gamma y)
    =\frac{\ind_{\pi\nmid\gamma}}\pi
                        \left(e_\pi(\gamma a/x)+\frac1{\pi-1}\right).
\]
It is zero for a nonunit $x$. Multiply the two expressions,
and apply Weil to the sums in $x$ with linear coefficient
a unit times $v$, allowing the inverse coefficient to vanish.
This gives \eqref{eq:path} including $v=0$. For a path of
length three and for a cycle the preceding absolute bounds
already give $\ll\pi^{-1/2}$ and $\ll\pi^{-1}$ after the
same normalization by the corresponding factors of $FF'$.

\section{Repeated primes and common divisors}\label{sec:rep}

We reduce the estimate of $\cN(|Z|)$ to arrays with
$FF'<R^{0.08}$, using \eqref{eq:rare} and the dependence
of each $b_t$ on its own label.

\subsect{Large total repetition}
We first need a second norm of one edge,
\[
            \frac1q\st_{d\bmod q}\|A_t(d)\|_2^2\les R^{1-2u}.
\]
In fact the square of each centered factor of \eqref{eq:centered}
is bounded by the indicator plus its mean on units. Expand
over divisors $j\mid t$. The conditions on the product give
one reduced class modulo $qj$ and weight at most $1/\ph(t/j)$.
There are $\les MN/(qj)$ pairs in that class by counting
products and their divisors, since $qj\ll MN$.
The sum over $d$ counts each pair once. The result is
$\les MN/(q^2 t)$ as required.
In the trace use Hilbert--Schmidt norms on two edges,
operator norms on the others, and Cauchy--Schwarz in $d$.
By \eqref{eq:op},
\begin{equation}\label{eq:traceop}
                         |Z|\les R^{1-2u+\mu}.
\end{equation}

The second bound of \eqref{eq:rare} gives $\cN(G)\les B$.
Indeed for least common multiple $l$ the four labels
have at most $\tau(l)^4$ choices. Sum $O(R^4/l)$ up to
$l\ll R^4$. At each prime of multiplicity $j$ in the array
the exponent in $G$ is $j-1$, while the exponent in $FF'$
is zero for $j=1$, zero or one for $j=2$, two for $j=3$
and four for $j=4$. Thus $F,F'\mid G$ and $FF'\le G^{4/3}$.
By \eqref{eq:interp},
\begin{equation}\label{eq:Gmean}
 \cN(\sqrt F)+\cN(\sqrt{F'})\les R^{1/2},\qquad
                  \cN(\sqrt{FF'})\les R^{2/3}.
\end{equation}
By \eqref{eq:traceop},
\[
          \cN(|Z|\ind_{G\ge R^2})\les
                B R^{-1-2u+\mu}\le R^{-4u-\zeta}.
\]
Henceforth $G<R^2$. Some prime divides just one label,
since otherwise $G\ge(\prod t_i)^{1/2}>R^2$. By
\eqref{eq:isolated} neither $\hh$ nor $\bk$ is the zero
vector on the support of \eqref{eq:poisc}.

\subsect{Large common divisors of the two arguments}
When $(C,J,q)>R^{0.01}$ use \eqref{eq:weil}, bounding the
gcd factor by the sum of $\sqrt e$ over $e\mid(C,J,q)$,
$e>R^{0.01}$. We may sum first over $e\mid q$, at a
divisor cost. For $e\le R^{2.02}$ enlarge any radius
below one to one. The total factor lost relative to
$\cH\cU$ is $\les R^{2\mu}$ even for equal
labels. Indeed each row and column period is at least $R$,
so $H_i\ge R^{\xi-n}$ and $U_j\ge R^{\xi-m}$. With the
enlarged radii the relative number of
solutions is
\[
  \les(1/e+R^{-0.9979}\sqrt F)(1/e+R^{-0.9979}\sqrt{F'}).
\]
Indeed fix the coordinate with smaller radius on each
side and count on the other one in a prescribed class
modulo $e$. Its enlarged radius is at least the geometric
mean of the original radii. Upon multiplication by
$\sqrt e$, the first product costs at most $R^{-0.015}$.
In $\cN$ the two cross terms cost $\les R^{-0.49}$
and the last product costs $\les R^{-0.31}$ by
\eqref{eq:Gmean}, since $1.01-2(0.9979)+2/3<-0.31$.
By \eqref{eq:bcost} the total is
$\les R^{b+2\mu-0.015}\les R^{-4u-0.006}$.

For $e>R^{2.02}$, all four coordinates are nonzero.
A zero in one pair forces the other to vanish since its
modulus is smaller than $e$. Let $P'_j$ be the product
of primes dividing precisely the two labels in column
$j$, and $D_l$ the product of primes on exactly $l$ edges
for $l=3,4$. Then $(P'_1,P'_2)=1$ and
$F'=P'_1P'_2D_3D_4^2$. Keep the gains on paths of length
three and cycles from Section~\ref{sec:edges}, as well as
\eqref{eq:path}. This gives
\begin{equation}\label{eq:columnpath}
       |W\cA|\les FF'\sqrt{\frac{(k_1,P'_1)(k_2,P'_2)}{F'}} .
\end{equation}
The determinant of any two solutions $e\mid J$ is
divisible by $e$ and has modulus $\le2U_1U_2<e$.
Thus all solutions are multiples $l(v_1,v_2)$ of one
primitive pair with $v_1v_2\ne0$, or the sum is empty.
For $0<|l|\le Z_0=\min_j U_j/|v_j|$ the sum of the
square root in \eqref{eq:columnpath} is
\[
  \les Z_0\sqrt{|v_1 v_2|/F'}
     \le\sqrt{U_1U_2/F'}\les R^{1-m}/F'
\]
by summing $(l,P'_1P'_2)^{1/2}$ over nonzero $l$.
Hence the total column cost for fixed rows and labels
is $\les R^{1-m} F$.

Now fix $t_1,t_2,t_3$. In particular $\theta$ is fixed.
Writing $x_i=f_i h_i$ gives $0<|x_i|\les R^{1-n}$, and
$e\mid C$ becomes
\[
                x_1t_4\equiv-\theta x_2 t_1 t_2/t_3\bmod e .
\]
Choose $f_2\mid t_3$ before $t_4$. There are
$\les R^{1-n}/f_2$ nonzero multiples $x_2$ of $f_2$.
For each one, the nonzero integer product on the left has
at most one possible value since twice its size bound is
less than $e$. It has $R^{o(1)}$ factorizations, each
determining both row frequencies. This cancels $f_2$
in the column cost. Finally
$\sum_{t_1,t_2}f_1\les R^2$ by summing on common divisors.
Use $\sqrt e\le\sqrt q$ in the original \eqref{eq:poisc}
and the second inequality of \eqref{eq:rare}. The result
in $\cN$ is
\[
  \les\frac B{R^4}R^{-2-4u}\,R^{1-m}\,R^{1-n}\,R^3
                     =B R^{-1-2u}\le R^{-4u-\zeta}.
\]

\subsect{A vanishing frequency at a repeated vertex}
On $(C,J,q)\le R^{0.01}$ the cost per array is
$\les R^{b+2\mu+0.005}$ by \eqref{eq:bcost}, including
the possible enlargement of radii. Remove $G\ge R^{1.04}$
using $\cN(G)\les B\le R$, at total cost in $\cN$ at most
$\les R^{b+2\mu+0.005-0.04}\les R^{-4u-0.02}$.
We may now assume $G<R^{1.04}$.

First consider the terms on which all frequencies are
nonzero. For primes occurring on two adjacent edges only,
collect the products $P_v$ of these primes by the central
vertex. At that vertex, of radius $V$ and frequency $l$,
the mean cost from \eqref{eq:path} is
\[
           \frac1V\sum_{0<|l|\le V}\sqrt{(l,P_v)/P_v}
                       \les P_v^{-1/2}
\]
by divisors, even for short intervals. The other repeated
components already save at least a fourth power of the
corresponding part of $FF'$. Thus, using the original radii,
\[
   \frac1{\cH\cU}\sum_{h_1h_2k_1k_2\ne0} |W\cA|/(FF')
                       \les (FF')^{-1/4}.
\]
This covers $FF'\ge R^{0.08}$ on these terms, by
\eqref{eq:bcost} and \eqref{eq:localrange}.

For a zero frequency take $h_1=0$ by symmetry. If
$f_1\le R^{0.96}$, then $H_1\gg R^{0.0379}$, and the
proportion $O(1/H_1)$ in the enlarged box suffices against
$R^{b+2\mu+0.005}$. Otherwise
$F'\le G^{4/3}/f_1\le R^{0.427}$.
The product $P'$ of primes dividing exactly the first
two labels is at least $f_1/F'>R^{0.533}$. At any of
these primes the leaf calculation of Section~\ref{sec:edges}
at central frequency zero gives a normalized factor
\[
                \ll(\alpha k_1+\beta k_2,\pi)/\pi
\]
for fixed units $\alpha,\beta$. Indeed a vanishing leaf
frequency kills that factor. Otherwise the product of
the two exponentials gives a normalized Ramanujan sum
and the three terms involving the centering constants
cost $O(1/\pi)$ altogether. Combine the two units at all
these primes by the Chinese remainder theorem. At fixed
$k_2$ summing over $k_1$ costs in the mean
$\les 1/P'+1/U_1$ by summing over divisors of $P'$.
Here $U_1\gg R^{0.5709}$, so this also suffices.
All these estimates hold for the sum of absolute values.

We are left with $FF'<R^{0.08}$. For these arrays we
can return to the whole sum in \eqref{eq:poisc}, since
the large common divisors have been bounded in absolute
value.

\section{A quadratic estimate for the local weights}\label{sec:columns}

Let $FF'=R^\lambda<R^{0.08}$.
Set $L_C=M_q(C;(H_i)_i)$, $L_J=M_q(J;(U_j)_j)$.
Transpose the array if necessary so that $L_C\le L_J$,
interchanging the forms, row and column variables, and
$m,n$ from this point on. All remaining arguments are
symmetric in the two sides until this choice. We will
need only that the coefficients of both forms are units.
Each radius is at least $R^{0.9179}$ up to absolute factors.

Use \eqref{eq:mov} for the weight $W\cA/(FF')$ of
\eqref{eq:poisc}, with $p=q$ and the whole kernel of $J$
in its box, of cardinality $L=L_J$. We claim that
\begin{equation}\label{eq:cmass}
          \cD\les\min\left((FF')^{-3/4}, L^{-1}+R^{-0.1}\right).
\end{equation}

\subsect{Repeated primes in mean square}
By convexity it suffices for the first bound to omit the
translations. Use the uniform bound from \eqref{eq:isolated}
on isolated edges. The product of primes on adjacent edges
is at most $FF'$, so every frequency interval covers complete
periods at bounded relative cost when summing a nonnegative
function of these residues. The complete average factors
over primes.

On a path with $l=2,3$ edges and $l+1$ vertices, Parseval
in the frequency variables gives for the mean square of the
local factor of $\cA$
\[
           \ll \pi^{3l-2(l+1)}\,\pi=\pi^{l-1}.
\]
Indeed the sum over vertex residues of the product of squared
kernels is $O(\pi)$ by successively summing leaves at bounded
cost. On a cycle omit one edge in this last estimate for a
bound $O(\pi^{12-8}\pi)=O(\pi^5)$ on the mean square.
Dividing by the parts of $(FF')^2$ gives $O(\pi^{-1})$,
$O(\pi^{-2})$ and $O(\pi^{-3})$, respectively.
This proves the first bound of \eqref{eq:cmass}.

\subsect{Distinct translations}
For the second bound, expand the adjacent components into
characters as in Section~\ref{sec:edges}. By the triangle
inequality for the quadratic norm, we can work with one
term of this expansion. Its weight is a product of the
remaining isolated factors and separate functions of
each frequency, including possible modulations.
The isolated factors in position $i,j$ occur at the
primes of
\[
                        d_{ij}=T_{ij}/[f_i,g_j].
\]
The two $d_{ij}$ in each column are coprime. Their product
$D_j$ is at least $R^2/(F g_j^2)\ge R^{1.84}$.

Expand the square of the translated weight. Equal translations
cost $\les1/L$. Otherwise choose a column $j$ on which the
two shifts differ by $s\ne0$. At fixed $\hh$ the two column
sums separate. Bound the other one by $\les1$. Shifting the
index in the chosen column leaves a correlation with weight
$\psi(k)$ bounded by a constant and supported on
$|k|,|k+s|\le U_j$. The separate row weights may be bounded
by one. By \eqref{eq:isolated} this correlation has the form
\[
   I(w)=\frac1{U_j}\sum_k \psi(k)
          L_{D_j}(wk)\ov{L_{D_j}(w(k+s))},\qquad
                   L_D(v)=\prod_{\pi\mid D}L_\pi(v).
\]
Here $w$ reduces to a fixed unit times $h_i$ at each
$\pi\mid d_{ij}$. Thus $w$ is uniform modulo $D_j$ if the
two row frequencies range independently over complete
residue systems modulo $d_{1j},d_{2j}$.

We have
\begin{equation}\label{eq:centered4}
 \frac1{D_j}\sum_{w\bmod D_j}|I(w)|^2
       \les U_j^{-1}+\sqrt{U_j/D_j}.
\end{equation}
Open the square at $k,k'$. For a prime dividing any of
$k,k+s,k',k'+s$ the product vanishes. At the other primes
use \cite[Corollary~3.3]{FKM} unless $\pi\mid 2s(k-k')$,
as in \eqref{eq:zeroindices}. Centering and removing zero
change the normalized local average by $O(\pi^{-1})$.
Thus the diagonal costs $\les1/U_j$ and off it the complete
average is $\les D_j^{-1/2}(s,D_j)^{1/2}(k-k',D_j)^{1/2}$.
Sum over nonzero differences and use $(s,D_j)\le2U_j$.
This proves \eqref{eq:centered4}.

In the mean square the price of completing the rows is
$\ll\prod_i(1+d_{ij}/H_i)\les R^{0.1642}$.
Since $U_j\les R^{1.0021}$ and $D_j\ge R^{1.84}$,
the right hand side of \eqref{eq:centered4} is
$\les R^{-0.41895}$. Taking the square root after completion
gives $\les R^{-0.1}$ for the mean absolute correlation of
any two different translations. This proves \eqref{eq:cmass}.

\section{Matching two arbitrary linear forms}\label{sec:match}

For $(C,J,q)>R^{0.01}$ use the absolute estimates of
Section~\ref{sec:rep}. On the rest, the terms with
$d=(J,q/q_*)>R^{0.025}$ have proportion $\les R^{-0.025}$,
by choosing $k_1$ last and summing over divisors. Their
cost is $\les R^{b+0.005-0.025}$ by \eqref{eq:bcost}.
It therefore suffices to treat the complete contribution for
each $d\le R^{0.025}$, with no restriction on $C$.
The common divisor estimates are in absolute value, so this
partition also applies when the rows and columns have been
interchanged depending on the array.

Apply Section~\ref{sec:shifts} with $p=q$, $\vartheta=1$,
$\Omega$ the exact gcd set in the doubled box, and
\begin{equation}\label{eq:cy}
       m_1=q/(q_*d),\qquad Y=R^{0.246-\lambda},
                \qquad V_i=\lfloor H_i/(4Y)\rfloor .
\end{equation}
Here $m_1$ denotes the squarefree modulus called $m$ in
that section. We have $\tau_\Omega\ll1/d$.
By Section~\ref{sec:edges}, at fixed translated column
indices the weight is a sum of products in the two row
frequencies with total cost $\les1$. On the two chosen
residue classes, each normalized product has bounded trace
norm. By convexity and the bound on $\tau_\Omega$ this proves
\eqref{eq:trace}. For $L\ge R^{0.05}$ the version of
\eqref{eq:amp} with the trivial kernel bound, together
with \eqref{eq:cmass}, costs $\les R^{-0.0125}$ before
\eqref{eq:bcost}. This suffices by \eqref{eq:localrange}.

\subsect{Lifting to a line}
Two integer vectors with $|v_i|\le100YH_i$ in the kernel
of $C$ modulo $m_1$ have determinant divisible by $m_1$.
Its modulus is $\les R^{2(1.0021+0.246)}$, whereas
$m_1\ge R^{3.958-\xi_0}$. Thus the determinant vanishes.
If one such vector is nonzero take $C_0$ to be the
determinant against it. Otherwise take $C_0(\hh)=h_1$.
This proves \eqref{eq:lift}, without any height hypothesis
on $\theta$ or $\eta$. For the multiplicity in
\eqref{eq:amp}, lifting to $q$ yields
\[
                        M\ll L_C q/m_1.
\]

\subsect{Preimages of shorter shifts}
For $V_-=\min V_i$, $V_+=\max V_i$, the quantity $\Gamma$
for $m_1$ in Section~\ref{sec:boxes} satisfies
\begin{equation}\label{eq:cgamma}
                              \Gamma\les L_C^{1/4}.
\end{equation}
Indeed, for $e\mid m_1$ let $M_e=M_e(C;(V_i)_i)$.
Choosing the coordinate of larger radius last gives
$M_e\ll V_1V_2/e+V_-$. There is also the bound
\[
                        M_e\ll1+\frac{q L_C}{Y e}.
\]
To see this take all sums of $\lfloor Y\rfloor$ points of
this kernel box. They remain in the box of radii $H_i$
and there are at least $\lfloor Y\rfloor(M_e-1)+1$ of them,
since $|A+B|\ge|A|+|B|-1$ for nonempty finite subsets
of the lexicographically ordered group $\Z^2$.
Lifting from $e$ to $q$ gives $O(q L_C/e)$ points.
Combining the two bounds for $e^{1/4}M_e/(V_1V_2)$ costs
$O(1+q^{1/4}/(V_1V_2))$ and
\[
  \ll\min\left(\frac{e^{1/4}}{V_+},
      \frac{q L_C}{Y V_1V_2 e^{3/4}}\right)
   \le \left(\frac{q L_C}{Y V_+^4 V_-}\right)^{1/4}.
\]
We have $V_-\gg R^{0.7519}$ since $H_i\gg R^{0.9979-\lambda}$.
For the product use
$H_1H_2\gg R^{2(0.9979)-\lambda}$ and
$\max H_i\gg R^{0.9979-\lambda/2}$. These give
\[
   Y V_+^4V_-\gg
     R^{5(0.9979)-(5/2)\lambda-4(0.246-\lambda)}
                      =R^{4.0055+(3/2)\lambda}.
\]
Since $\sigma\le4.001$, this proves \eqref{eq:cgamma}.

\subsect{The two norms}
For $L<R^{0.05}$ combine the two estimates in
\eqref{eq:cmass} by their geometric mean. Since $L_C\le L$
we obtain
\[
    \cD^{1/4}\Gamma^{1/4}(L_C L_J)^{1/32}
       \les (FF')^{-3/32} L^{-1/8} L^{1/16+1/16}
                 =(FF')^{-3/32}.
\]
The remaining factor $(q/m_1)^{1/32}$ from $M$ in
\eqref{eq:amp} is absorbed by $\tau_\Omega^{7/32}$ up
to the allowed losses. The term from the zero differences
costs $\les(Y/\min H_i)^{1/4}\les R^{-0.7519/4}$.
For the other term, use
$\cH\cU\gg R^{4+4u-\lambda}$, $\sigma=4-2b$ and
\eqref{eq:bcost}. Including the required factor $R^{4u}$,
the exponent of the $32$nd power is at most
\[
  32b+128u-3\lambda+\sigma-(0.246-\lambda)
             -(4+4u-\lambda)
       =30b+124u-0.246-\lambda\le-0.001-\lambda
\]
up to the allowed losses. Since $0.001/32>0.00002$, this
bounds the remaining contribution to $\cN(|Z|)$ by
$\les R^{-4u-0.00002}$. Together with Section~\ref{sec:rep}
this proves Proposition~\ref{prop:centre} by \eqref{eq:goalcentre}.

\section{Products in the identity for primes}\label{sec:primes}

We turn to Theorem~\ref{th:main}. Write $\cL=\log X$ in
the rest of the paper. We recall the product reduction of
\cite[\S7]{Bal} with the changes required by the positions
of the maxima in \eqref{eq:result}.

\subsect{Endpoints}
Start with $\Lambda$. Fix all choices in the maxima, allowing
an arbitrary complex phase of modulus at most one for each
pair $q,r$. The number of representations of $\ell$ as $qr$
is at most $\tau(\ell)$. We may discard $\tau(\ell)>\cL^D$
with $D$ sufficiently large. Indeed the trivial bound for
each discrepancy is $O(\cL(X/\ph(\ell)+1))$. Use an extra
factor $\tau(\ell)\cL^{-D}$ on this set and the usual divisor
moment bounds. Likewise discard powerful parts of $\ell$
exceeding $\cL^{D'}$, by the count at the beginning of
Section~\ref{sec:disp} with $D'$ large in terms of $D,A$.
The Bombieri--Vinogradov theorem with a maximum over the
endpoint now treats $\ell\le\sqrt X\,\cL^{-B_1}$, with
$B_1$ sufficiently large. The difference between the
coprime and unrestricted means of $\Lambda$ costs
$O(\omega(\ell)\cL/\ph(\ell))$ per modulus.

For the other moduli use a grid of spacing $X\cL^{-B_2}$
for the endpoint, removing also the initial segment of this
length. Counting integers in an interval and in a progression
bounds the combined cost by
\[
  \ll\cL^{D+1}\sum_{\ell\le Y}
             \left(X\cL^{-B_2}/\ph(\ell)+1\right)
           \ll \cL^{D+1}(X\cL^{1-B_2}+Y).
\]
Choose $B_2>A+D+5$. It suffices to prove arbitrary
logarithmic savings at each fixed grid point. A subset of
pairs belonging to a given point can be retained using
zero coefficients, without changing any list.

\subsect{The product boxes}
For $l\le X$ use Heath-Brown's identity \cite{HB}
\[
 \Lambda(l)=\sum_{j=1}^6(-1)^{j-1}\binom6j
            (\mu_{\le X^{1/6}}^{*j}*1^{*(j-1)}*\log)(l).
\]
Here $*$ is Dirichlet convolution, $1$ the constant sequence
and $\mu_{\le Z}(n)=\mu(n)\ind_{n\le Z}$. The formula follows
by expanding $(\ind_{\{1\}}-\mu_{\le X^{1/6}}*1)^{*6}$,
which vanishes on this interval, and using $\Lambda*1=\log$.

Use nonnegative smooth partitions of relative width
$O(\cL^{-B_3})$ on the at most twelve variables, keeping the
sharp upper bounds of the M\"obius weights. Normalize the
logarithm by $\cL$. In scale coordinates the free variables
have weights supported in $[1,2]$ with
$\|\psi^{(j)}\|_\infty\ll ((j+1)\cL)^{Cj}$ for some fixed
$C$ and every $j\ge0$. For instance take differences of
successive dilations of the integral of a normalized
$\exp(-1/(t(1-t)))$ on $0<t<1$, extended by zero before
integration. On complex discs of radius a small multiple of
$\min(t,1-t)$ the exponential is bounded by
$\exp(-c/\min(t,1-t))$. Cauchy's formula therefore gives
the stated bounds after scaling. Take the transition width
$\cL^{-B_3}$ and the dilation ratio $1+\cL^{-B_3}$,
continuing the partition past both endpoints.

Discard boxes meeting a boundary on the product. Their
combined absolute weights at an integer $l$ are
$O(\cL\tau(l)^{12})$ on intervals of length $O(X\cL^{-B_3})$,
by nonnegativity of the partitions. The total cost at a grid
point is $\ll X\cL^{C'-B_3}$, by \cite[Lemma~10.9]{May}
on containing intervals of that length, both for the chosen
classes and after averaging over reduced classes. Indeed
$X\cL^{-B_3}\ge X^{0.99}$ for large $X$ and
$\sum_{\ell\le Y}\tau(\ell)^C/\ell\ll\cL^{O_C(1)}$.
Here $C'$ is independent of $B_3$, so choose $B_3>B_2$
sufficiently large. Then the containing intervals can also
be taken with positive lower endpoint, as required in that
lemma with shift zero. Only $\cL^{O(1)}$ boxes remain.

Let $x$ be the product of the scales in one box. We have
$X\cL^{-O(1)}\le x\ll X$. Factors supported only at one
are scalars of scale one. All other scales can be taken
at least one and their lower endpoints so that each group
of combined scale $N$ lies in $n\sim N$, since all widths
are relatively small. Each group has coefficients bounded
by a fixed divisor power up to an absolute factor.

\subsect{Siegel--Walfisz estimates}
For each group of scale $N\ge x^{0.39}$ we have
\eqref{eq:sw} with a fixed $B'$ independent of the requested
saving. For $v$ larger than a sufficiently large power of
$\cL$, use Cauchy--Schwarz, the second moment of a divisor
power and $O(1+N/v)$ representatives. For smaller $v$, fix
all but one variable of scale $Z\ge x^{0.03}$, which exists
since there are at most twelve. If the fixed part is not
coprime to $vh$ there is no contribution. A free variable
uses inclusion--exclusion on $h$ and partial summation,
with error $O(\tau(h)\cL^{O(1)})$.
For a M\"obius variable use
\[
    \mu(n)\ind_{(n,h)=1}=(\mu*\ind_{\{d:\ d\mid h^\infty\}})(n),
\]
where $d\mid h^\infty$ means that all prime factors divide $h$.
For $d\le\sqrt Z$ use Siegel--Walfisz for $\mu$ on the scale
$Z/d$ with partial summation, retaining the sharp cutoff.
For larger $d$ use
\[
  \sum_{\substack{d\mid h^\infty\\d>\sqrt Z}}\frac1d
   \le Z^{-1/4}\prod_{\pi\mid h}(1-\pi^{-1/2})^{-1}
   \le Z^{-1/4}\tau(h)^2 .
\]
The same product bounds the full harmonic sum.
The remaining variables contribute at most
$O((N/Z)\cL^{O(1)})$.

For two such groups of lengths $N,M$ with $NM=x$, and
$g_h(l)=(\alpha*\beta)(l)\ind_{(l,h)=1}$, it follows that
for fixed $\sigma_0>0$ and all $B>0$,
\begin{equation}\label{eq:below}
 \sum_{v\le x^{1/2-\sigma_0}}\max_{a\in G_v}
         \abs{\sum_l g_h(l)\Delta_v(l,a)}
                 \ll_{B,\sigma_0}\tau(h)^{C_1} x\cL^{-B}
\end{equation}
with $C_1$ fixed independently of $B$. Indeed apply
\eqref{eq:ls} and its small conductor argument with
auxiliary coprimality to $h$ in both groups. The
large sieve estimate is unchanged and the small conductor
argument with auxiliary integer $dh$ costs at most an
additional $\tau(h)^{B'}$. The largest conductor is now
at most $x^{1/2-\sigma_0}$.

\subsect{Where to cut the product}
Divide $q,r$ into dyadic ranges $Q,R$, writing
$QR=x^{1/2+\gamma}$, $\rho=\log_x R$. Then
$-o(1)\le\gamma\le\delta+o(1)$ and $\rho\in I+o(1)$.
Fix a sufficiently small $\eps>0$ depending on $I,\delta$
and take
\[
                   b_0=1/2+3\delta-\rho+\eps .
\]
The left endpoint in \eqref{eq:band} implies
$0.39<b_0<2/5$. If a subproduct of the scales has exponent
in $[b_0,1-b_0]$ to base $x$, take that group and its
complement. Write $N=x^{1/2-\beta}$ for the shorter length
and $M=x^{1/2+\beta}$ for the longer one. For
$\beta\ge3\delta+\eps$ the second assertion of
Theorem~\ref{th:away} gives the required bound with all
classes. To check this, put $\gamma_+=\max(\gamma,0)$.
Then $Z=x^{2\gamma_+}$, $K=x^{\rho-\beta-\gamma}$ and
$\beta\le\rho-3\delta-\eps$. The two strict conditions
on $K$ follow with fixed gaps. The other conditions follow
from the upper endpoint of \eqref{eq:band} as in
\eqref{eq:strip}, since $\gamma_+\le\delta+o(1)$ and
$\gamma_+-\gamma=o(1)$.
We treat $0\le\beta\le3\delta+\eps$ in the next section.

\subsect{Three smooth variables}
Suppose no subproduct has exponent in $[b_0,1-b_0]$.
If one exponent exceeds $1-b_0$, the variable is free.
For fixed remaining variables, counting and partial summation
give discrepancy $\ll\cL^{O(1)}$ on it. If the remaining
product is a nonunit both terms vanish, and the error from
counting units in the mean costs $O(\tau(qr)/\ph(qr))$.
The total per pair is $\ll x^{b_0+o(1)}$, which suffices.

Otherwise all exponents are below $b_0$. Write $m$ for
the sum of those at most $1-2b_0$, and $z_i$ for the
remaining ones. Adding the small ones in succession, starting
at zero or at any $z_i$, cannot jump across $[b_0,1-b_0]$.
Thus $m<b_0$ and $m+z_i<b_0$. Every two of the $z_i$
have sum above $2-4b_0\ge b_0$ and therefore above
$1-b_0$. Four would have sum greater than one and two
or fewer give total below $2b_0$ including $m$. Hence
there are three. Adding the three inequalities gives
$1+2m<3b_0$. These three variables are free because their
scales exceed $x^{1-2b_0}>X^{1/6}$.

Use \cite[Proposition~5.4]{May} for the three smooth weights
and the divisor-bounded convolution on the remaining variables.
A scalar at one can use scale $3/4$. As noted after Proposition~5.1 of \cite{May}, the excess
$\gamma$ may be slightly negative. The required condition
with fixed gaps is
\[
    m<\min\left(\rho-4\gamma,\
                    (1/2+\gamma-\rho)/2-2\gamma\right).
\]
The first follows from $(3b_0-1)/2<\rho-4\delta$ with a
fixed gap, precisely because $\rho>1/10+17\delta/5$ with
a gap and $\eps$ is sufficiently small. The second follows
from $\rho<0.101$ and $m<0.1$. The saving parameter in
that proposition may be taken large enough also for the
derivative and divisor bounds.

\section{Lifting the choices and completing the proof}\label{sec:choices}

For $0\le\beta\le3\delta+\eps$, keep the lists on $q$
and the assignments on each pair $q,r$. For each divisor
$v\mid qr$ write $I_v$ for the indicator of the projected
class, $J_v$ for $\ind_{(\,\cdot\,,v)=1}/\ph(v)$ and
$\Delta_v=I_v-J_v$. Write
\[
             r=d a,\qquad q_0=qd ,
\]
where $a$ is the product of those primes in $r$ occurring
just once in $qr$. Thus $a$ is squarefree, $(a,q_0)=1$,
$d\le\cL^{D'}$ and the powerful part of $q_0$ is
$\le\cL^{D'}$. Expand the product of $J_\pi+\Delta_\pi$
over primes of $a$. On a product of the two variables we get
\begin{equation}\label{eq:split}
 \Delta_{q_0a}=J_a\Delta_{q_0}
       +\sum_{\substack{ht=a\\t>1}}J_h I_{q_0}C_t,\qquad
 I_{q_0}C_t=\sum_{ij=t}\mu(i)J_i\Delta_{q_0j}\quad(t>1).
\end{equation}
The second equality follows by expanding the centered
factors in \eqref{eq:centered} and using
$\sum_{i\mid t}\mu(i)=0$.

\subsect{Terms below the square root}
Take a fixed sufficiently small $\eps_0>0$.
Since $q_0\le x^{0.401}$ for large $X$, the first term
is covered by \eqref{eq:below} at fixed $d,a$, with auxiliary
integer $a$ and weight $1/\ph(a)$. For $q_0t<x^{1/2-\eps_0}$
use the second identity of \eqref{eq:split}. At fixed $d,h,i$,
the modulus $q_0 j$ specifies $qr=hi q_0 j$ and arises
at most $\tau(qr)\le\cL^D$ times. Use \eqref{eq:below}
with auxiliary integer $hi$ and weight $1/\ph(hi)$.
All remaining sums, including the sum over $d$, cost
fixed powers of the logarithm since
$\sum_{h,i\le X}\tau(hi)^{C_1}/\ph(hi)\ll\cL^{O(1)}$.

\subsect{The parameters of Proposition~\ref{prop:centre}}
In the remaining terms fix $d,h,q_0$ and take $t\sim R_1$.
Write $z=\log_x h$ and $v=\log_x R_1$. With $\rho,\gamma$
as in Section~\ref{sec:primes}, the parameters of
\eqref{eq:localrange} for $q_0,R_1$ satisfy
\begin{align}
 0\le z&\le\gamma+\eps_0+o(1),&
 v&=\rho-z+o(1),\notag\\
 u&=(\gamma-z)/v+o(1),&
 \sigma&=(1/2+\gamma-\rho)/v+o(1),\notag\\
 n&=-\beta/v-u,\quad m=\beta/v-u,&
 2vb&=5\rho-1/2-\gamma-4z+o(1).                      \label{eq:location}
\end{align}
The constants in the dyadic intervals change exponents by
$o(1)$. Choose $\eps,\eps_0$ sufficiently small in terms
of $\delta,I$, then take $X$ large. In particular $v>0.1$
with a fixed gap since $\rho>0.1+3.4\delta$ with a gap.
Hence $-0.00001\le u\le0.00051$, $|m|,|n|\le0.0021$ and
$\mu\le0.0016$, using $\delta<1/19926$. The lower bound
$\sigma\ge3.983$ follows from
$(1/2-\rho)/\rho\ge(1/2)(2442/245)-1-o(1)$.
The upper bound $\sigma\le4.001$ follows from
$v>0.1$ and $\rho>0.1+3.4\delta$.

Put $e_*=(5\rho-1/2+15\delta)/(2\rho)$.
The upper endpoint of \eqref{eq:band} implies
$245e_*+72\delta/\rho<2$ with a gap.
Since $v\mu\le3\delta-\gamma+z+O(\eps+\eps_0)+o(1)$,
including the case of slightly negative $u$, we have
\begin{align*}
 2v(b+4u+2\mu)
       &\le5\rho-1/2+15\delta-8z+O(\eps+\eps_0)+o(1),\\
 2v(30b+124u)
       &\le30(5\rho-1/2)+218\delta-368z+o(1).
\end{align*}
Dividing the main bounds by $2(\rho-z)$ gives decreasing
functions of $z$. At zero the two upper bounds are at
most $2/245$ and $60/245$, strictly below $0.00817$ and
$0.245$, respectively. This verifies \eqref{eq:localrange}.

\subsect{The list after lifting}
Take all units modulo $q_0$ projecting into the chosen
$\cB\subseteq G_q$. Their quotients project into $\cB/\cB$,
so there are at most $d X^\nu$ distinct quotients.
By the identity for $\mu+2u$ in Section~\ref{sec:centre},
\[
 v(\mu+2u)=(\beta+\gamma-z)_++(-\beta+\gamma-z)_++o(1)
                  \le4\delta-z+O(\eps+\eps_0)+o(1).
\]
Indeed if both parts contribute their sum is $2(\gamma-z)$,
and if neither contributes use $z\le\delta+\eps_0+o(1)$.
Thus
\[
            v(1-\mu-2u)\ge
                  \rho-4\delta-O(\eps+\eps_0)-o(1).
\]
Choose $\zeta,\eps,\eps_0$ sufficiently small in terms of
$I,\delta,\nu$. The strict gap in $\nu<\inf I-4\delta$
gives $dX^\nu\le R_1^{1-\mu-2u-\zeta}$, as $d$ is at
most a fixed power of $\cL$.
For fixed $d,h,q_0$ each $t$ specifies the original
$q,r$. The coprimality from $J_h$ can be inserted in the two
coefficient sequences independently of $t$. Include the
chosen phases in $\lambda_t$. Proposition~\ref{prop:centre}
now gives, rescaling the two divisor bounds by $x^{o(1)}$,
a total on this range
\[
                     \ll\frac{x^{1+o(1)}}{q_0\ph(h)}R_1^{-c(\zeta)}.
\]
Summing over $q_0,h,d$ and the dyadic intervals preserves a
power saving. This completes the product estimates and thus
\eqref{eq:result} for $\Lambda$ after restoring the partitions
and the grid.

\subsect{Removing prime powers}
For $k=2,3$ a reduced class has at most
$(2k)^{1+\omega(\ell)}=X^{o(1)}$ $k$th roots modulo $\ell$
by the unit groups at prime powers. Thus the contribution of
squares and cubes, including the means and multiplicities,
is $O((\sqrt X+Y)X^{o(1)})$ in the sum of discrepancies.
For $k\ge4$ even $O(YX^{1/4+o(1)})$ suffices. Partial
summation over the remaining weighted primes preserves the
maxima, proving Theorem~\ref{th:main}.

\subsect{A second divisor for the full maximum}
We give a consequence using an additional input for the
central range.
\begin{cor}\label{cor:any}
Keep $I,\delta,Y$ as in Theorem~\ref{th:main} and fix
$\eta>0$. Consider the moduli $\ell\le Y$ having one divisor
$r$ with $\log_X r\in I$ and a divisor $V$, with $v=\log_X V$,
satisfying either row below with gaps at least $\eta$,
\[
 \begin{array}{c|cc}
     s &\text{lower condition}&\text{upper condition}\\ \hline
     6 & 18\delta<v & 13v+23\delta<1/2\\
     8 & 16\delta<v & 17v+31\delta<1/2 .
 \end{array}
\]
There is no required divisibility or coprimality relation
between $r$ and $V$. For $f=\Lambda$ or $\ind_{\Pp}$,
\[
     \sum_{\ell}\max_{a\in G_\ell}E_f(X,\ell,a)
                             \ll_{A,I,\delta,\eta} X(\log X)^{-A}.
\]
\end{cor}

\begin{proof}
Choose one representation per modulus. Section~\ref{sec:primes}
already gives all required estimates except for
$0\le\beta\le3\delta+\eps$. For this range use
\cite[Proposition~3.1 and \S7, central range]{Dil} with
the divisor $V$. We specify the parameter check because
the other divisor in that paper is not assumed here.
Put $\ell=q_1 T$ with $T$ the squarefree part of $V$ made of
primes occurring just once in $\ell$, so
$\log_x T=v+o(1)$. Use \eqref{eq:split} with $q_1,T$
and the same estimates below $x^{1/2-\eps_0}$.
For $ht=T$ with $q_1t\ge x^{1/2-\eps_0}$ write $t\sim R_2$,
$z=\log_x h$, $v_1=\log_x R_2=v-z+o(1)$,
$\gamma=\log_x\ell-1/2$. In applying that proposition take
the longer length first. Its two size parameters are
$u_1=\max(0,\gamma-z)/v_1$ and $t_0=u_1+\beta/v_1$,
using dyadic representatives for $\gamma$.
The two exponents of the lengths divided by $q_1$ are
$1+t_0-2u_1,1-t_0$ up to $O_\delta(\eps_0)+o(1)$.
For $v_0=\max(u_1,t_0/4)$ we have
\[
 v_0\le\frac{\delta-z/4}{v-z}+O_\delta(\eps+\eps_0)+o(1)
      \le\delta/v+O_\delta(\eps+\eps_0)+o(1).
\]
Also, up to $O_\delta(\eps+\eps_0)+o(1)$,
\[
 \log_x q_1-(2s+4s v_0)v_1
             \ge1/2-(2s+1)v-(4s-1)\delta .
\]
Indeed $4v_0v_1\le\gamma-z+3\delta$ up to these errors
and $\gamma\le\delta+o(1)$. The two row conditions give
the required gaps, first fixing the gaps in the proposition
and then taking $\eps,\eps_0$ small enough for its length
tolerance. Each $t$ at fixed $h,q_1$ specifies $\ell$ and
may carry an arbitrary pair of classes. The power saving
from that proposition sums over $q_1,h$ as above since on
$q_1\sim Q_1$ we have $Q_1 R_2^{1-u_1}\ll\sqrt x$.
This proves the corollary.
\end{proof}

\Needspace{8\baselineskip}
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
mathematical investigation, proofs, writing, literature search,
programming and internal reviews.
No part is claimed to have been verified and understood by a human.
The file \texttt{Choices.lean} checks selected steps, including
the short kernel bound (\texttt{short\_kernel}), the overlap
of the two estimates (\texttt{cover}) and the quotient condition
(\texttt{budget\_slack}). The program \texttt{choices\_checks.py}
tests finite identities, including the conductor projection and
the local transforms. Neither covers the analytic estimates.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10pt}{12.4pt}\selectfont

\endgroup


\begin{thebibliography}{99}
\raggedright
\interlinepenalty=10000
\setlength{\itemsep}{2.5pt}

\bibitem{Bomb}
E.~Bombieri, \emph{On the large sieve}, Mathematika \textbf{12}
(1965), 201--225. \doi{10.1112/S0025579300005313}.

\bibitem{BFI}
E.~Bombieri, J.~B.~Friedlander and H.~Iwaniec, \emph{Primes in
arithmetic progressions to large moduli}, Acta Math.
\textbf{156} (1986), 203--251. \doi{10.1007/BF02399204}.

\bibitem{BFIerr}
E.~Bombieri, J.~B.~Friedlander and H.~Iwaniec,
\emph{Some corrections to an old paper}. \arp{1903.01371v1}.

\bibitem{Drap}
S.~Drappeau, \emph{Sums of Kloosterman sums in arithmetic
progressions, and the error term in the dispersion method},
Proc. Lond. Math. Soc. \textbf{114} (2017), 684--732.
\doi{10.1112/plms.12022}. Cited version \arp{1504.05549v4}.

\bibitem{EH}
P.~D.~T.~A.~Elliott and H.~Halberstam,
\emph{A conjecture in prime number theory},
Symposia Mathematica \textbf{4} (1970), 59--72.
\href{https://zbmath.org/0238.10030}{Zbl 0238.10030}.

\bibitem{FKM}
\'E.~Fouvry, E.~Kowalski and Ph.~Michel, \emph{A study in sums
of products}, Philos. Trans. Roy. Soc. A \textbf{373} (2015),
no. 2040, 20140309. \doi{10.1098/rsta.2014.0309}. Cited version
\arp{1405.2293v2}.

\bibitem{FKMS}
\'E.~Fouvry, E.~Kowalski, Ph.~Michel and W.~Sawin,
\emph{Bilinear forms with trace functions}. \arp{2511.09459v4}.

\bibitem{HB}
D.~R.~Heath-Brown, \emph{Prime numbers in short intervals and a
generalized Vaughan identity}, Canad. J. Math.
\textbf{34} (1982), 1365--1377. \doi{10.4153/CJM-1982-095-9}.

\bibitem{Irving}
A.~J.~Irving, \emph{The divisor function in arithmetic progressions to
smooth moduli}, Int. Math. Res. Not. IMRN \textbf{2015} (2015),
6675--6698. \doi{10.1093/imrn/rnu149}. Cited version
\arp{1403.8031v2}.

\bibitem{IK}
H.~Iwaniec and E.~Kowalski, \emph{Analytic Number Theory},
Amer. Math. Soc. Colloq. Publ. \textbf{53}, 2004.
\doi{10.1090/coll/053}.

\bibitem{KMS}
E.~Kowalski, Ph.~Michel and W.~Sawin,
\emph{Stratification and averaging for exponential sums:
bilinear forms with generalized Kloosterman sums},
Ann. Sc. Norm. Super. Pisa Cl. Sci. (5) \textbf{21} (2020),
1453--1530.
\href{https://doi.org/10.2422/2036-2145.201805_002}{\texttt{10.2422/2036-2145.201805\_002}}.
Cited version \arp{1802.09849v5}.

\bibitem{LiMulti}
R.~Li, \emph{Primes in arithmetic progressions to large moduli
with multilinear weights}. \arp{2611.29075v2}.
See also \href{https://hexagonmath.org/2612.01824v1}{Hexagon 2612.01824v1}.

\bibitem{LiFixed}
R.~Li, \emph{Bombieri--Vinogradov up to $1/2+2^{-2^{319}}$
with fixed residue classes}, \hc{2612.09014v1}.

\bibitem{MayI}
J.~Maynard, \emph{Primes in arithmetic progressions to large
moduli I: Fixed residue classes}, Mem. Amer. Math. Soc.
\textbf{306} (2025), no. 1542. \doi{10.1090/memo/1542}.
Cited version \arp{2006.06572v2}.

\bibitem{May}
J.~Maynard, \emph{Primes in arithmetic progressions to large
moduli III: Uniform residue classes}, Mem. Amer. Math. Soc.
\textbf{306} (2025), no. 1544. \doi{10.1090/memo/1544}.
Cited version \arp{2006.08250v1}.

\bibitem{Myung}
W.~Myung, \emph{Primes in arithmetic progressions to large moduli
beyond $21/40$ (fixed residue) and beyond $1/2$ with uniform
residue classes}, version 1.0.1, 2026.
\doi{10.5281/zenodo.24753126}.

\bibitem{Pasc}
A.~Pascadi, \emph{Smooth numbers in arithmetic progressions
to large moduli}, Compos. Math. \textbf{161} (2025), 1923--1974.
\doi{10.1112/S0010437X2500747X}. Cited version \arp{2304.11696v3}.

\bibitem{Bal}
B.~Pouly, \emph{Primes in arbitrary residue classes to moduli
with prescribed divisors}, preprint, 2026.
\doi{10.5281/zenodo.25442357}. \hc{2612.04742v1}.

\bibitem{Div}
B.~Pouly, \emph{Primes in arbitrary residue classes for more than
two fifths of the moduli just beyond the square root}, preprint,
2026. \doi{10.5281/zenodo.25459713}. \hc{2612.04983v1}.

\bibitem{Dense}
B.~Pouly, \emph{Short factors in convolutions over densely
divisible moduli}, Zenodo (2026).
\doi{10.5281/zenodo.25557527}. \hc{2612.06470v1}.

\bibitem{Trees}
B.~Pouly, \emph{Three divisors and the distribution of primes
in arbitrary residue classes}, preprint, 2026.
\doi{10.5281/zenodo.25678400}. \hc{2612.09101v1}.

\bibitem{Dil}
B.~Pouly, \emph{Short sums of modular inverses and primes in arbitrary
residue classes}, Zenodo (2026).
\doi{10.5281/zenodo.25688002}. \hc{2612.09326v1}.

\bibitem{Column}
B.~Pouly, \emph{Primes in a fixed residue class beyond the square
root}, version~3, 2026.
\doi{10.5281/zenodo.25683559}. \hc{2612.08760v3}.

\bibitem{Cubic}
B.~Pouly, \emph{The cubic norm of a convolution and primes in a fixed
residue class}, Zenodo (2026).
\doi{10.5281/zenodo.25699099}. \hc{2612.09689v1}.

\bibitem{Heights}
B.~Pouly, \emph{Primes in short intervals and residue classes
of small rational height}, Zenodo (2026).
\doi{10.5281/zenodo.25700054}. \hc{2612.09709v1}.

\bibitem{Rakh}
F.~Z.~Rakhmonov, \emph{Uniform distribution of products of
two primes in arithmetic progressions and applications to
binary additive problems}. \arp{2612.33502v1}.

\bibitem{QST}
W.~Sawin, A.~Forey, J.~Fres\'an and E.~Kowalski,
\emph{Quantitative sheaf theory}, J. Amer. Math. Soc.
\textbf{36} (2023), 653--726. \doi{10.1090/jams/1008}.
Cited version \arp{2101.00635v4}.

\bibitem{Vino}
A.~I.~Vinogradov, \emph{On the density conjecture for
Dirichlet $L$-series}, Izv. Akad. Nauk SSSR Ser. Mat.
\textbf{29} (1965), 903--934. English translation, Amer.
Math. Soc. Transl. (2) \textbf{82} (1969), 9--46.
\doi{10.1090/trans2/082/02}.

\bibitem{Xu}
J.~Xu, \emph{Stratification for multiplicative character sums},
Int. Math. Res. Not. IMRN \textbf{2020} (2020), 2881--2917.
\doi{10.1093/imrn/rny096}. Cited version \arp{1709.01663v1}.

\bibitem{Zhou}
W.~Zhou, \emph{Third-order uniformity and primes in a fixed
residue class}, 2026. \hc{2612.09480v1}.
\end{thebibliography}
\end{document}